\documentclass[11pt,reqno]{amsart}
\newcommand{\AuthorName}{Alex Example}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,textwidth=155mm,textheight=238mm,centering]{geometry}
\usepackage{xcolor,booktabs,enumitem,needspace,array,capt-of}
\setlist{itemsep=1pt,topsep=4pt,leftmargin=2em}

\usepackage{etoolbox}
\setlist[enumerate]{label=\textup{(\arabic*)}}
\definecolor{ink}{HTML}{174965}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\newcommand{\PaperAuthor}{Márton Hraboczki}
\date{January 1, 2027}

\makeatletter
\def\@maketitle{%
  \thispagestyle{plain}
  \begingroup\centering
  {\fontsize{17}{21}\selectfont\bfseries\@title\par}
  \vskip 8pt
  \ifdefempty{\PaperAuthor}{}{{\large\PaperAuthor\par}\vskip 3pt}%
  \ifx\@date\@empty\else{\normalsize\@date\par}\fi
  \endgroup\vskip 7pt}
\def\ps@paper{\ps@plain
  \def\@evenhead{\normalfont\scriptsize\hfil\leftmark{}{}\hfil}%
  \def\@oddhead{\normalfont\scriptsize\hfil\rightmark{}{}\hfil}%
  \let\@mkboth\markboth}
\def\l@section{\@tocline{1}{0pt}{1pc}{2.25em}{}}
\renewcommand{\tocsection}[3]{%
  \makebox[1.45em][r]{\@ifnotempty{#2}{#2.}}\hspace{.8em}#3}
\renewcommand{\@secnumfont}{\bfseries}
\renewcommand{\section}{\@startsection{section}{1}{\z@}
  {-31pt plus -4pt minus -3pt}{12pt plus 2pt}
  {\normalfont\fontsize{14.8}{18}\selectfont\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}
  {-24pt plus -3pt minus -2pt}{8pt}
  {\normalfont\fontsize{13}{16}\selectfont\bfseries\raggedright}}
\makeatother
\newcommand{\introhead}[1]{%
  \par\addvspace{24pt plus 3pt minus 2pt}%
  {\normalfont\fontsize{13}{16}\selectfont\bfseries\raggedright
   \noindent #1\par}\nobreak\vspace{7pt}\noindent\ignorespaces}
\newcommand{\minorhead}[1]{%
  \par\addvspace{17pt plus 2pt minus 1pt}%
  {\normalfont\large\itshape\raggedright
   \noindent #1\par}\nobreak\vspace{5pt}\noindent\ignorespaces}
\newenvironment{summarytext}
  {\par\begingroup\leftskip=1em\rightskip=1em
   \noindent\textbf{Abstract}\par\nobreak\vspace{4pt}\noindent\ignorespaces}
  {\par\vspace{11pt}\noindent\normalsize\textbf{AI disclosure}\par\nobreak\vspace{3pt}
   \noindent \AIStatement\par\endgroup}
\newtheoremstyle{result}{12pt}{7pt}{\itshape}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\newtheoremstyle{concept}{12pt}{7pt}{\normalfont}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{concept}
\newtheorem{dfn}[thm]{Definition}

\newtheorem{exm}[thm]{Example}
\theoremstyle{result}
\newtheorem{main}{Theorem}

\pretocmd{\section}{\Needspace{10\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\introhead}{\Needspace{7\baselineskip}}{}{}
\pretocmd{\minorhead}{\Needspace{5.5\baselineskip}}{}{}
\AtBeginEnvironment{thebibliography}{\raggedright}
\newcommand{\markresult}[1]{\BeforeBeginEnvironment{#1}{\Needspace{5.7\baselineskip}}}
\forcsvlist{\markresult}{dfn,lem,thm,prop,cor,exm,rem,main}
\BeforeBeginEnvironment{proof}{\Needspace{4.4\baselineskip}}
\usepackage{tikz,bookmark}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{accent}{HTML}{0A5B5B}
\definecolor{grey}{HTML}{425969}
\hypersetup{pdfauthor={\AuthorName},hypertexnames=false,bookmarksnumbered=true,bookmarksdepth=2,bookmarksopen=false,pdflang=en}
\newcommand{\AIStatement}{The proofs and the manuscript were developed using GPT-6.3. Claude was used for critical review and local corrections.}
\newcommand{\topic}[1]{\par\addvspace{7pt}\noindent{\bfseries #1}\enspace\ignorespaces}
\allowdisplaybreaks[2]
\newcommand{\NN}{\mathbb N}

\newcommand{\code}[1]{\ulcorner #1\urcorner}
\newcommand{\seq}[1]{\langle #1\rangle}
\newcommand{\defeq}{\mathrel{:=}}
\newcommand{\inc}{\sqsubseteq}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallbib}{\small\setlength{\itemsep}{4pt}\setlength{\parskip}{0pt}}
\newcommand{\PA}{\mathsf{PA}}
\newcommand{\HA}{\mathsf{HA}}
\newcommand{\CA}[1]{\Pi^1_{#1}\text{-}\mathsf{CA}_0}
\newcommand{\Ta}{\mathsf T_1}
\newcommand{\Tb}{\mathsf T_2}
\newcommand{\TI}{\operatorname{TI}}
\newcommand{\Prf}{\operatorname{Prf}}
\newcommand{\Con}{\operatorname{Con}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Acc}{\operatorname{Acc}}
\newcommand{\twosame}{\equiv_{\Pi^0_2}}
\newcommand{\ap}{\mathbin{\cdot}}

\newcommand{\running}{Strict positivity in intuitionistic arithmetic}
\hypersetup{pdftitle={Strict positivity is weaker than positivity in intuitionistic arithmetic with generalised inductive definitions}}
\newcommand{\D}{\mathsf D}
\newcommand{\Smu}{\mathsf S_\mu}
\newcommand{\Sm}{\mathsf S_{\mu\nu}}
\newcommand{\Pm}{\mathsf P_{\mu\nu}}
\newcommand{\Pmu}{\mathsf P_\mu}
\newcommand{\Hi}[1]{\mathsf P_\mu[#1]}
\newcommand{\Hm}[1]{\mathsf P_{\mu\nu}[#1]}
\newcommand{\Rm}[1]{\mathsf R[#1]}
\newcommand{\Bi}[1]{\mathsf B_{#1}}
\newcommand{\Bc}[1]{\mathsf C_{#1}}
\newcommand{\V}{\Vdash}
\newcommand{\Supp}{\operatorname{supp}}

\newcommand{\Run}{\operatorname{Run}}
\newcommand{\Ev}{\operatorname{Ev}}
\newcommand{\Sol}{\operatorname{Sol}}
\newcommand{\prg}{\operatorname{Prog}}
\newcommand{\LO}{\operatorname{LO}}
\newcommand{\ord}{o_{\mathrm{TI}}}
\newcommand{\ot}{\operatorname{ot}}

\newcommand{\WI}{\mathsf W}

\newcommand{\ID}{\mathsf{ID}}
\newcommand{\QT}{\mathsf{QT}}

\newcommand{\fn}[1]{\mathcal F(#1)}

\begin{document}
\title{Strict positivity is weaker than positivity in\\[3pt]intuitionistic arithmetic with generalised\\[3pt]inductive definitions}
\maketitle
\markboth{\running}{\running}
\begin{summarytext}
We separate two extensions of Heyting arithmetic by a universal arithmetical sentence. With full induction and definable invariants, positive least fixed points prove consistency of the theory of strictly positive least and greatest fixed points. Two nested least binders with one non-strict recursive occurrence suffice. One equation yields a provably total function eventually dominating all functions proved total by iterating numerical reflection along orders certified by the strict theory. We obtain the separation by reducing strict recursion to accessibility and constructing a truth definition for that language. We classify intermediate fragments by counting changes of polarity along recursive dependencies. Successive levels are separated by consistency statements, even when the size of strictly positive components is unrestricted.
\end{summarytext}

\begingroup\leftskip=1em\rightskip=1em\medskip
\par\endgroup

\begingroup
\hypersetup{linkcolor=black}
\tableofcontents
\endgroup
\section{Introduction}\label{p:intro}

Curzi and Melgaard \cite[Section 7]{CM} record an expectation that restricting positive fixed points to strictly positive ones preserves proof-theoretic strength. For generalised inductive definitions in intuitionistic arithmetic we obtain a negative answer. The difference is already visible in a statement about finite strings of proof symbols. The setting matters. Number induction is available for every formula of the expanded language. A fixed point may depend on a predicate still being defined outside it.

\begin{main}[Separation]\label{p:mainA}
Over Heyting arithmetic write $\Pmu$ for positive least fixed points and $\Sm$ for strictly positive least and greatest fixed points, with the schemes of Definition~\ref{p:gen}. Then
\[
             \Pmu\vdash\Con(\Sm),\qquad
             \Sm\nvdash\Con(\Sm)\quad\text{if $\Sm$ is consistent}.
\]
The first assertion uses a single additional predicate definition over the strict least fixed point language. It has two nested least binders and one occurrence of the outer letter under two implication domains.
\end{main}

In the companion paper \emph{Numerical computation by strictly positive finite and circular proofs} we study a related question of Curzi and Das \cite[Section 8]{CD}. There the input is a proof and the output is a number obtained by cut reduction. Here the object of comparison is the set of sentences a theory proves. In particular the consistency sentence in Theorem~\ref{p:mainA} separates the theories without using the classification of programs.

\topic{A first example} An occurrence of $X$ in $(X\to A)\to B$ has positive polarity. It violates strict positivity because it lies in an implication domain. This example alone gives little evidence of a difference in strength. If $A,B$ are independent of $X$, intuitionistic reasoning gives
\begin{equation}\label{p:example}
 \mu X.((X\to A)\to B)\ \equiv\ (B\to A)\to B,\qquad
 \nu X.((X\to A)\to B)\ \equiv\ A\to B.
\end{equation}
Indeed, for the displayed operator $F$, $F(\bot)\equiv B$ and $B$ implies $L=F(B)$. Given $B\to A$ and $L$ one obtains $B$ and then $A$. Thus $L\to A$ is equivalent to $B\to A$ and $L$ is fixed. Every pre-fixed point contains $B$, hence $L$. For the greatest point, $F(C)$ always entails $A\to B$, and $h:A\to B$ sends $k:(A\to B)\to A$ to $h(kh)$. More general propositional elimination results are known \cite{GGS}.

Arithmetic permits a different construction because a recursive call may carry the code of a new formula and an assignment. A single implication clause for truth on such codes can be reused at any depth. Here is the full plan of the separation, with $\D$ denoting iterated accessibility.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,box/.style={draw=accent!70,fill=accent!4,rounded corners=2pt,minimum width=24mm,minimum height=8mm,text=ink},every node/.style={font=\small}]
\node[box] (s) at (0,0) {$\Sm$};
\node[box] (d) at (5.9,0) {$\D$};
\node[box] (p) at (0,-1.7) {$\Pmu$};
\node[box] (c) at (5.9,-1.7) {$\Con(\D)$};
\node[box] (t) at (11,-1.7) {$\Con(\Sm)$};
\draw[->,thick,accent] (s)--node[above,text=ink]{proof translation}node[below,text=ink]{at $\bot$} (d);
\draw[->,thick,accent] (p)--node[above,text=ink]{truth for $\D$} (c);
\draw[->,thick,accent] (c)--node[below,text=ink]{in $\HA$} (t);
\draw[->,densely dashed,grey] (3.76,0) to[out=-58,in=102] (7.5,-1.66);
\end{tikzpicture}
\end{center}
\noindent The dashed arrow records which syntactic verification licenses the lower implication. The proof separates into two statements.
\begin{enumerate}
\item By Sections~\ref{p:real} and \ref{p:cross}, $\Pmu$ proves $\Con(\D)$ while $\Sm$ cannot if $\D$ is consistent. This uses only the external proof transformation for $\Pi^0_2$ conclusions. It already rules out equality of arithmetical consequences.
\item Section~\ref{p:direct} checks the transformation on proof codes in $\HA$. This gives Theorem~\ref{p:mainA} and, in Theorem~\ref{p:iter}, a uniform result for iterated consistency. Theorem~\ref{p:allnumerical} and Corollary~\ref{p:dominates} replace these steps by numerical reflection and give one function dominating the resulting classes. The proofs in Sections~\ref{p:systems}--\ref{p:firstspeed} use only first-order arithmetic and the indicated induction principles.
\end{enumerate}

\topic{How much stronger?}
Write $T\twosame T'$ for equality of numerical universal-existential consequences with primitive recursive matrix. Write $\fn{T}$ for the numerical functions computed by indices whose totality is provable in $T$. In the following comparisons $\Ta=\CA1$ and $\Tb=\CA2$.
\begin{main}[Numerical strength]\label{p:joint}
For first-order arithmetic with the stated schemes,
\[
   \D\twosame\Smu\twosame\Sm\twosame\Ta,\qquad
   \Pmu\twosame\Pm\twosame\Tb .
\]
\end{main}

Equality on $\Pi^0_2$ sentences has a specific meaning here. No equality of the full classical and intuitionistic theories is claimed. Between the intuitionistic theories $\Sm,\Smu,\D$ we obtain the stronger conclusion of agreement on all formulas of $\D$ in Theorem~\ref{p:good}. Corollaries~\ref{p:ordfirst} and \ref{p:equalTI} give the ordinal comparison for transfinite induction with a free predicate, $\ord(\Sm)<\ord(\Pmu)=\ord(\Pm)$. Proposition~\ref{p:small} and Theorem~\ref{p:bb} exhibit a predicate with no strict replacement and a nonrecursive gap in proof lengths even on common universal theorems of $\HA$.

\topic{Relation to earlier interpretations}
The comparison depends on which variables a definition can still call. In his discussion of interleaving, Berger \cite[p.~2536]{Berger} mentions the strength of the intuitionistic version of the $\mu$-calculus. His later account \cite[slide 23]{BergerTalk} explicitly allows non-strictly positive definitions in the comparison attributed to Tupailo. Tupailo \cite{Tup} studies monotone inductive definitions in explicit mathematics. For our precise comparison we use the first-order argument of Curzi and Das \cite[Proposition 7.5 and Appendix C]{CD}. One clause sends $t\in X$ to $\neg\neg(t\in X)$. Applied to a live recursive argument, that clause preserves its polarity but violates strict positivity. This is the point at which the classical-to-intuitionistic reduction for general positivity ceases to give a lower bound for the strict fragment.

A second distinction concerns the order of definition. In a finite iteration, completed predicates are coefficients. They may occur in either polarity even under the strict convention. When a new definition can call a \emph{live} outer predicate, the same freedom would change the recursion itself. Section~\ref{p:limits} explains why a sequence of completed definitions cannot provide the separation above at the numerical level.

Abbott, Altenkirch and Ghani \cite{AAG} construct nested strictly positive inductive and coinductive types from containers in Martin-Löf categories with W-types. There is a parallel with Lemma~\ref{p:factor}. In the present arithmetic the branching data are extracted from a realizing program, and accessibility discharges the well-founded part of a request relation. We must also transport evidence through arbitrary definable invariants. The categorical construction supplies useful intuition for the reduction. The arithmetic comparison needs these additional proof transformations.

\topic{Guide to the theories}
Throughout, a subscript on $\mathsf S$ or $\mathsf P$ lists the available binders. A bracketed index bounds a dependency rank, and a subscript on an $\mathsf{ID}$ theory counts iterations.
\begin{center}\small
\begin{tabular}{@{}p{.225\linewidth}p{.70\linewidth}@{}}
\toprule
Notation & Role in the argument\\\midrule
$\D$ & Accessibility over previously defined edges. The target of number realizability.\\
$\Smu,\Sm$ & Strict definitions over $\HA$, with zero implication domains on every return to its own binder.\\
$\Pmu,\Pm$ & Positive definitions over $\HA$, allowing any even number of domains on such a return.\\
$\mathcal E$ & Strict least definitions over one additional predicate satisfying a fixed equation, Section~\ref{p:direct}.\\
$\ID_n,\Ta,\Tb$ & Classical calibrations. There are $n$ iterations in $\ID_n$ with $\ID_0=\PA$. The two comprehension theories are defined above.\\
$\Bi d,\Bc d$ & Intuitionistic and classical systems of $d$ signed levels, Section~\ref{p:blocks}.\\
$\Hi d,\Hm d,\Rm d$ & Restrictions on nesting inside a recursive component. The last allows arbitrary strictly positive components.\\
$\mathsf J_s,\mathsf L_d,\mathsf O_s$ & Counts of crossings, linear binders and non-strict references, Definition~\ref{p:crosscount}.\\
\bottomrule
\end{tabular}
\end{center}

\topic{Reading order}
Sections~\ref{p:real} and \ref{p:cross} prove Theorem~\ref{p:mainA} by factoring strict definitions through accessibility and then defining truth for the resulting language. Section~\ref{p:direct} gives a second proof that also yields iterated numerical reflection. Sections~\ref{p:ord} and \ref{p:firstspeed} treat ordinals, elimination and proof lengths. Section~\ref{p:earlyend} identifies the numerical strength of the endpoints. Readers interested in the hierarchy can pass from Section~\ref{p:direct} to Section~\ref{p:more}, returning to the numerical comparison as needed. Only Section~\ref{p:circles} uses the classical comparison theorem for cyclic derivations in \cite{Mix}.

\section{Languages and induction principles}\label{p:systems}

Use first-order intuitionistic logic with $\bot,\land,\lor,\to,\forall,\exists$, equality and the axioms of $\HA$. All number-induction instances in the expanded language are available. We work with a finite arithmetic signature. Fixed primitive recursive coding operations, relations and tests stand for their provably functional or decidable definitions. Proofs can be expanded before coding. Arithmetic $\Pi^0_2$ sentences are taken in the form $\forall x\exists y\,D(x,y)$ with a primitive recursive test, allowing tuple coding. We include the universal subclass by a dummy witness. Write $T[U]$ for the same theory with an uninterpreted unary predicate available throughout all schemes.

\begin{dfn}[Generalized fixed points]\label{p:gen}
For predicates write $A\inc B$ for $\forall x(A(x)\to B(x))$ and $A=B$ for the two inclusions. The notation $(\sigma Xx.L)(t)$ binds the predicate $X$ and the argument $x$ in $L$, with $\sigma=\mu$ or $\nu$. Further parameters are allowed. For every admitted invariant $B$, with capture-free substitution, take
\begin{align*}
 L(\mu L)&\inc\mu L, & (L(B)\inc B)&\to(\mu L\inc B),\\
 \nu L&\inc L(\nu L), & (B\inc L(B))&\to(B\inc\nu L).
\end{align*}
Only the first line is used for $\mu$ alone. The predicate bound by each binder is checked in its own body, including across nested binders. In $\mathsf P$ every path to that predicate crosses an even number of implication domains. In $\mathsf S$ the number must be zero. All predicate variables other than explicitly designated parameters are bound in actual formulas. Open operators are templates. A fixed tuple of arguments is encoded by a single number.
\end{dfn}

Monotonicity in a positive parameter and antitonicity in a negative one follow simultaneously by formula induction. If $F(Z)\inc G(Z)$, pointwise for all substitutions, $\mu G$ is pre-fixed for $F$, while $\nu F$ is post-fixed for $G$. These are the binder steps. This argument also gives extensionality, and the missing inclusions of the fixed point equations follow by applying the extremality rules to $L(\sigma L)$. All such arguments use individual definable predicates. No second-order quantifier is intended.

\begin{dfn}[Accessibility]\label{p:access}
Starting with arithmetic formulas, close under the logical operations and under $\Acc_R(x)$ for every previously formed relation $R(x,y)$, with extra parameters held fixed. Write
\[
 [R]Z(x)=\forall y(R(x,y)\to Z(y)).
\]
Give $\Acc_R$ the two rules for $\mu Z.[R]Z$ with arbitrary invariants in the resulting language. This is $\D$. Thus $R$ may itself involve accessibility, but has no access to the variable being bound by this occurrence of $\Acc$.
\end{dfn}

In particular $\D$ embeds into $\Smu$. A strict nested definition can do more at the level of syntax. For example, inside $\mu X$ one may form $\mu Y.(X\lor [R]Y)$. In the proof below the effect of this open occurrence of $X$ will be represented by a relation of requests generated by finite $R$-paths.

\topic{Coding convention}
We fix codes of finite lists, terms, assignments and formula trees with primitive recursive projections, freshening and capture-free substitution. An assignment has a default value outside its recorded support. Codes of invalid expressions are redirected to fixed defaults. Induction on codes below means complete number induction on height or on the length of a derivation. For the arithmetic of proofs a finite alphabet and explicit witnesses for axiom instances suffice, so $\Prf_T(p,c)$ is primitive recursive. Extra abbreviations in the mathematical notation are immaterial to this choice.

\section{Realizers and the removal of strict components}\label{p:real}

Our realizability clauses are a variant of number realizability \cite{Kleene}. Let $\Ev(e,u,v)$ express that program $e$ on $u$ returns $v$, and write $e\ap u$ for the partial value. Use
\[
 \Run(e,u,Q)\defeq (e\ap u\mathord\downarrow)\ \land\
                \forall v\,(\Ev(e,u,v)\to Q(v)).
\]
By determinism this is equivalent to $\exists v(\Ev(e,u,v)\land Q(v))$. We write $\mathrm{force}(e)=e\ap0$ and $\mathrm{delay}[D]$ for an index performing the computation $D$ when supplied with $0$. The operation making the index is total. We never infer termination of $D$ from that fact.

\subsection{The form of a demand}

Write $e\V A$ for the realization predicate. At arithmetic atoms, falsity and the external parameter $U(t)$, it is the atom itself. At an open recursive letter $X(t)$ it is an assigned relation $\rho_X(t,e)$. Suppressing assignments, the clauses are
\begin{align*}
 e\V (A\land B)&\iff (e_0\V A)\land(e_1\V B),\\
 e\V (A\lor B)&\iff(e_0=0\land e_1\V A)\lor(e_0=1\land e_1\V B),\\
 e\V \exists x\,A(x)&\iff e_1\V A(e_0),\\
 e\V \forall x\,A(x)&\iff \forall a\,\Run(e,a,\lambda b.\ b\V A(a)),\\
 e\V (A\to B)&\iff \forall a\,\bigl(a\V A\to\Run(e,a,\lambda b.\ b\V B)\bigr).
\end{align*}
At a binder define
\begin{equation}\label{p:thunk}
 \widehat L(Z)(a,e)=\Run(e,0,\lambda b.\ b\V_{\rho[X:=Z]} L(X,a)),
 \qquad e\V(\sigma Xx.L)(a)\ \iff\ (\sigma\widehat L)(a,e).
\end{equation}
For unrestricted formulas one may first read this in the full powerset of $\NN$ externally. Positive and negative occurrences are respectively monotone and antitone in the realizing relations. The same induction works internally whenever the indicated extremal predicates are available. We give their construction for the strict case.

\begin{lem}[Two extremal predicates]\label{p:box}
Let $R^*$ be reflexive transitive closure, coded by finite paths. For $K(Z)=L\land[R]Z$ the following formulas satisfy the indicated rules in $\D$.
\begin{equation}\label{p:boxeq}
 \nu K=[R^*]L,\qquad
 \mu K=\Acc_R\land[R^*]L.
\end{equation}
The argument holds relative to arbitrary previously defined relations in any theory admitting the indicated accessibility predicates.
\end{lem}
\begin{proof}
Put $H=[R^*]L$. Splitting off the first step of a nonempty path gives $H=L\land[R]H$. From $Z\inc K(Z)$, induction on path length gives $Z\inc H$. Also $\Acc_R\land H$ is fixed, since $[R]$ preserves conjunction. Given $K(B)\inc B$, use the invariant $H(s)\to B(s)$ for accessibility induction. If $H(s)$, all successors satisfy $H$ and thus $B$ by the induction hypotheses. Together with $L(s)$ this gives $B(s)$.
\end{proof}

The single-layer accessibility factorization is due to Buchholz \cite[Section 6, Lemma 6.1]{Bu}. See also Rüede and Strahm \cite[pp. 5--6]{RS} for the related reduction for iterated fixed point theories. The additional step needed here is to retain arbitrary open predicate dependencies while passing through both kinds of nested extremal binder. This is what allows an entire strict component to be removed at once.

\begin{lem}[Factoring open variables]\label{p:factor}
Suppose each designated letter $X_i$ occurs strictly positively in a strict expression. Interpret the remaining inputs by previously available predicates. With $s$ coding the number environment and realizer, the realizing relation is effectively of the form
\begin{equation}\label{p:factorform}
 C(s)\land\bigwedge_{i<k}\forall q\,(E_i(s,q)\to\rho_{X_i}(q)),
\end{equation}
where $q$ codes an argument and a realizer, and $C,E_i$ do not depend on the designated relations. Only accessibility over already constructed relations is used. Closed subexpressions independent of all active letters may be supplied as arbitrary coefficients.
\end{lem}
\begin{proof}
An open atom contributes the demand $q=\seq{t,e}$, with base condition $\top$. At the other atoms put the atom in $C$ and take empty demands. For conjunction, intersect the two base conditions and take the union of each pair of demand relations after projecting the two realizers. For disjunction require a legal tag and the corresponding base condition. Take the union of the demands guarded by their tags. This is equivalent intuitionistically by the disjointness of the tags. For existence insert the witness and project the evidence.

For a universal quantifier let $G(u)=\top$, and for an implication let $G(u)$ say that $u$ realizes the antecedent. The crucial point is that $G$ is independent of every designated letter. If $C',E_i'$ are the data for the output, take
\begin{align*}
 C(e)&=\forall u\,(G(u)\to e\ap u\mathord\downarrow)
 \ \land\ \forall u,v\,(G(u)\land\Ev(e,u,v)\to C'(u,v)),\\
 E_i(e,q)&=\exists u,v\,(G(u)\land\Ev(e,u,v)\land E_i'(u,v,q)).
\end{align*}
The extra argument $u$ can be ignored in $C'$ for implication. The delay in \eqref{p:thunk} uses the same calculation at the single input $0$.

For $\sigma Y.L$ designate $Y$ as well. After the delay the operator is
\[
 \widehat L(Z)(s)= C(s)\land\bigwedge_i [E_i]\rho_{X_i}(s)\land [R]Z(s).
\]
Here $R$ is the demand relation for $Y$, independent of $Z$ and of the other designated arguments. The environment retained by the binder is part of the state and is unchanged by $R$. By Lemma~\ref{p:box} the new base condition is $[R^*]C$, conjoined with $\Acc_R$ for $\mu$. The new demand for $X_i$ is
$\exists t\,(sR^*t\land E_i(t,q))$. This finishes the induction.
\end{proof}

The proof is valid with arbitrary substitutions of definable relations for the designated letters. Realization commutes with formula substitution up to provable equivalence. Indeed at a binder the two bodies are equivalent for each candidate by the induction hypothesis. Substituting each extremal solution in the rule for the other gives both inclusions. This also proves independence of the particular factorizations used at different occurrences.

The restriction in Lemma~\ref{p:factor} can be seen already in a one-point example. In the external interpretation, $\neg\neg X$ has all indices as realizers if $X$ has any, and none otherwise. Applying this to $\{0\}$ and $\{1\}$ shows failure to preserve nonempty families of intersections. Every expression of the form \eqref{p:factorform} preserves them. This separation of operators alone would say nothing about theorems of arithmetic.

\begin{exm}[A demand passing through a greatest fixed point]\label{p:requestexample}
Take an open $X$ and a binary relation $R$. Suppress numerical evidence for a moment and consider
\[
           V_X=\nu Y.\lambda a.\bigl(X(a)\land [R]Y(a)\bigr).
\]
On a chain $0R1R2$ with no other edges, $V_X(0)$ asks for $X(0),X(1),X(2)$. Add the edge $2R1$. The requests at $0$ are unchanged. Replacing $\nu$ by $\mu$ now makes the value at $0$ false even if every request is true. In Lemma~\ref{p:factor} the elements reached are pairs of data and evidence. The factor $\Acc_R$ records precisely this extra obligation after $R$ has become the relation on those pairs.
\end{exm}

\subsection{Programs witnessing extremality}

A map $f:\rho\Rightarrow\tau$ is a partial recursive program such that
\[
 \forall a,e\,\bigl(\rho(a,e)\to \Run(f,\seq{a,e},\lambda b.\tau(a,b))\bigr).
\]
Programs below can carry supplementary parameters. The recursive index equations we use are available already in $\HA$. If $s(i,a)$ specializes the first input of $i$ to $a$, take an index $b$ for $(a,x)\mapsto K(s(a,a),x)$. Then $h=s(b,b)$ satisfies $h(x)\simeq K(h,x)$, where $\simeq$ includes common divergence. Both simulations are verified on finite computation records. This construction only produces an index.

\begin{lem}[Transport]\label{p:map}
Given maps for parameters occurring with specified polarities in a formula $A$, one obtains a map on realizers of $A$, uniformly in those indices. A negative parameter requires a map in the reverse direction. Parameters occurring in both polarities may be kept fixed. This is provable in $\D$ for strict formulas, and in any extension in which the realizability clauses have the indicated extremality rules for all definable predicates.
\end{lem}
\begin{proof}
At an atom use its assigned map or the identity. At a pair transform both components, at a tag transform the selected component, and keep an existential witness. A universal realizer is postcomposed with the map on outputs. For $B\to C$ first apply the map for $B$ with the two assignments interchanged, then the original program, then the map for $C$. An unchanged subformula permits the identity map.

At $\sigma Y.L$ let $V,W$ be the old and new solutions. Let $m(\vec f,h)$ be the already constructed transport for the smaller body, with $h$ the forward map for $Y$. Use the index
\begin{equation}\label{p:recmap}
 h(a,e)=\mathrm{delay}\,[m(\vec f,h)(a,\mathrm{force}(e))].
\end{equation}
In the least case use $Q(a,e)=W(a,h(a,e))$. The map $h:Q\Rightarrow W$ is available by definition. Thus on $\widehat L_{\rm old}(Q)$ the smaller transport produces a realizer of the new body at $W$. By \eqref{p:recmap} and closure of $W$ we get $Q$, whence $V\inc Q$.

In the greatest case use $Q(a,b)=\exists e\,(V(a,e)\land b=h(a,e))$. Now $h:V\Rightarrow Q$ is available. Unfold $V$ and apply the smaller transport to obtain $Q\inc\widehat L_{\rm new}(Q)$. Greatestness gives $Q\inc W$. Both cases use the map on an auxiliary relation for which its correctness is immediate, avoiding any assumption about the recursive computation.
\end{proof}

\begin{thm}[Realizability]\label{p:realization}
For every $\Sm$ derivation there is a partial recursive index whose correctness on realizing environments is provable in $\D$. The same implication holds relative to external predicate letters. In the standard numbers with actual extremal fixed points, it holds for $\Pm$. In particular
\[
       \D\twosame\Smu\twosame\Sm.
\]
\end{thm}
\begin{proof}
Induct on a natural deduction derivation. An assumption is projected from the environment. Conjunction pairs and projects, disjunction inserts a tag and branches on it, and existence pairs a witness with evidence and unpacks that pair. Implication abstracts a program over the next input and applies it in elimination. Universals use the same operations on number inputs. There is no realizing environment for falsity. Equality and the defining equations preserve realization by substitution. For induction iterate the step program on the number, starting with the base realizer. Number induction on the resulting computation with its realization predicate proves termination and correctness. These steps use no oracle for truth. The closure map for $\mu$ delays the given body evidence, and unfolding $\nu$ forces the input.

Let $B$ be the invariant and $R_B$ its realizing relation. Write $r(a,b)$ for the two successive applications of a realizer of the inclusion premise. With $m$ the map for $L$ from Lemma~\ref{p:map}, define in the inductive case
\[
 h(a,e)\simeq r(a,m(h)(a,\mathrm{force}(e))),\qquad
 Q(a,e)=\Run(h,\seq{a,e},\lambda b.R_B(a,b)).
\]
By definition $h:Q\Rightarrow R_B$. On $\widehat L(Q)$ the forced input exists. The body map terminates there, yielding evidence for $L(B)$ by substitution. Applying $r$ proves $Q$. Leastness gives $\mu\widehat L\inc Q$, including termination.

For coinduction set
\[
 h(a,b)=\mathrm{delay}\,[m(h)(a,r(a,b))],\qquad
 Q(a,e)=\exists b\,(R_B(a,b)\land e=h(a,b)).
\]
The total index construction gives $h:R_B\Rightarrow Q$. The premise and the map for $L$ give $Q\inc\widehat L(Q)$, so $Q\inc\nu\widehat L$. In both cases an outer universal returns the appropriate specialized program index. Lemmas~\ref{p:box} and \ref{p:factor} supply the required extremal predicates internally. Externally the same proof uses extremality on the full powerset.

At $\forall x\exists y\,D(x,y)$ one application gives the witness and its test evidence. A primitive recursive test can be expressed by equality, or one can use induction on decidable bounded formulas, constructing realizers uniformly for the true cases. The reverse inclusions follow from the syntax.
\end{proof}

\section{Reflection with one non-strict occurrence}\label{p:cross}

We give a small definition of truth for $\D[U]$. This is a separate argument from the general hierarchy below. In particular, its consistency consequence has no dependence on the two endpoint identifications in Theorem~\ref{p:mainC}.

\subsection{Two crossed least fixed points}

Suppose $K(P,N)$ is positive in $P$ and negative in $N$. Put
\begin{equation}\label{p:crossdef}
 G(N)=\mu Q.K(Q,N),\quad H(P)=K(P,G(P)),\quad
 S=\mu P.H(P),\quad T=G(S).
\end{equation}
All these binders are positive. Antitonicity of $G$ yields a useful strengthening of the equations.

\begin{lem}\label{p:crossed}
One has $S=G(T)$ and $T=G(S)$, so each side is least with the other parameter held fixed.
\end{lem}
\begin{proof}
Put $B=G(T)$. From $S=K(S,T)$ we have $B\inc S$. Therefore $T=G(S)\inc G(B)$, whence $K(B,G(B))\inc K(B,T)=B$. Leastness of $S$ gives $S\inc B$.
\end{proof}

Equality of $S$ and $T$ on arbitrary states is unnecessary and can fail. For example $K(P,N)=\neg N$ on a two-element Boolean algebra gives the two different values. We will identify the two copies only on well-formed formula states.

\subsection{The operator}

Let $s(c,\eta)$ code a formula and a number assignment, $w(c,\eta,a)$ an accessibility query, and $i(l,r)$ an implication with two state arguments. Use disjoint tags. For the parameter $U$ fix any target predicate $V$ independent of the two active letters, with fresh external parameters. Write $s_B=s(B,\eta)$ and $t^\eta$ for a term value. The following table specifies $K(P,N)$ by a finite guarded disjunction. At an invalid state use $\bot$.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
State & Requirement\\
\midrule
$s(t=u,\eta)$, $s(\bot,\eta)$ & $t^\eta=u^\eta$, respectively $\bot$\\
$s(U(t),\eta)$ & $V(t^\eta)$\\
$s(B\mathbin\circ C,\eta)$, $\circ\in\{\land,\lor\}$ &
 $P(s_B)\mathbin\circ P(s_C)$\\
$s(B\to C,\eta)$ & $P(i(s_B,s_C))$\\
$s(Qx.B,\eta)$, $Q\in\{\forall,\exists\}$ &
 $Qa\, P(s(B,\eta[x:=a]))$\\
$s(c,\eta)$, $c=\Acc_{x,y.R}(t)$ & $P(w(c,\eta,t^\eta))$\\
$w(c,\eta,a)$ for the same $c$ &
 $\forall b\, P(i(s(R,\eta[x:=a,y:=b]),w(c,\eta,b)))$\\
$i(l,r)$ & $N(l)\to P(r)$\\
\bottomrule
\end{tabular}
\end{center}
For $V=\bot$ every nonrecursive test is arithmetic. After expanding $H$ in \eqref{p:crossdef} there is exactly one occurrence of the outer letter $P$ that traverses implication domains. It traverses two. The inner binder is strict. This count refers to the defining expression for $S$. We do not restrict the number of copies of a formula in a proof.

\begin{exm}[Following the exceptional occurrence]\label{p:follow}
For the arithmetic test $0=0$ write $a$ for its formula state. At the formula $(0=0)\to\bot$ one first moves to the state $i(a,s_\bot)$. In the outer row its value is
\[
                 G(P)(a)\to P(s_\bot).
\]
The inner row for $G(P)$ has its own implication test $P(l)\to Q(r)$. Thus the left-hand occurrence of $P$ in this latter test is inside two antecedents in the defining expression for $S$. The two displayed tests are reused for every coded implication. For the particular state $a$ evaluation immediately uses the equality row, so no further recursive traversal is necessary. Counting occurrences in the definition and counting traversals on an input are different operations.
\end{exm}

\begin{lem}[The accessibility slice]\label{p:slice}
For $Z=G(N)$ and fixed $c,\eta$ as in the table, $W(a)=Z(w(c,\eta,a))$ is exactly $\Acc_{R^N_\eta}(a)$, where
\[
 R^N_\eta(a,b)=N(s(R,\eta[x:=a,y:=b])).
\]
\end{lem}
\begin{proof}
The equation for $i$ gives $W=[R^N_\eta]W$. For $[R^N_\eta]B\inc B$ define a predicate $Q$ on all states. On the chosen $w(c,\eta,a)$ put $B(a)$. On $i(l,w(c,\eta,b))$ put $N(l)\to B(b)$. Elsewhere put $\top$. The tags and selected indices are decidable. The $i$ row is closed by construction and the $w$ row by the hypothesis. Thus $K(Q,N)\inc Q$, whence $Z\inc Q$ and $W\inc B$. Including the auxiliary $i$ states in the restriction is essential.
\end{proof}

\begin{thm}[Parameterized reflection]\label{p:reflectD}
For each fixed $V$ the formula $\Tr_V(c,\eta)=S(s(c,\eta))$ satisfies all compositional clauses for $\D[U]$ in $\Pmu$, with $V$ interpreting $U$. In particular
\begin{equation}\label{p:reflD}
 \Pmu\vdash\forall p,c,\eta\,(\Prf_{\D[U]}(p,c)\to\Tr_V(c,\eta)).
\end{equation}
Here and below parameters of the chosen $V$ remain free.
\end{thm}
\begin{proof}
By Lemmas~\ref{p:crossed} and \ref{p:slice}, the two copies on formula states obey the expected equations with the opposite copy used for an implication domain or the accessibility edge. Prove agreement on all assignments by induction on the height of the coded formula. At an implication both arguments have lower height. For an accessibility query, the edge predicates agree at every pair by the induction hypothesis on $R$. The associated accessibility predicates agree by the two leastness instances. The other cases are immediate from the table. Replacing the opposite copy now gives the ordinary clauses.

For clarity we detail the internal proof of reflection, which will also be used for other signatures. Truth respects agreement on the free number variables and
\[
 \Tr_V(\code{B[t/x]},\eta)\ \longleftrightarrow\
 \Tr_V(\code B,\eta[x:=t^\eta])
\]
uniformly on codes for free substitutions. Prove these two assertions together by height induction. At a binder freshen the local coordinates, use the induction hypothesis at all updated assignments, and apply extensionality of the resulting operator. At $\Acc$ these are the two assignments for the endpoints of the edge. For each fixed formula $A$ this gives disquotation $\Tr_V(\code A,\eta)\leftrightarrow A[V/U](\eta)$ by an external structural induction.

Induct on a coded deduction with a list of open assumptions. At every assignment, truth of the assumptions entails truth of the conclusion. For implication introduction extend the list by the antecedent. For universal introduction vary the fresh coordinate, using agreement on the free variables of the assumptions. For existential elimination use the witness and freshness in the conclusion. The remaining logical rules follow from the corresponding connectives and the substitution lemma. The equality axioms follow by replacement of equal term values. The finite arithmetic base is true, and every coded number-induction instance uses the single target predicate $a\mapsto\Tr_V(c_0,\eta[x:=a])$ for its coded formula $c_0$.

For accessibility closure use the closure in Lemma~\ref{p:slice}. At an induction instance with coded invariant $c_1$, the premise after substitution says $[R^{\Tr_V}_\eta]B\inc B$ for $B(a)=\Tr_V(c_1,\eta[x:=a])$. Apply the leastness from the lemma to this target predicate. The code $c_1$ is a number parameter of this one instance. This explains why no bound on the complexity of the object invariant is required. Taking the empty assumption list gives \eqref{p:reflD}.
\end{proof}

\begin{cor}[An equation suffices]\label{p:eqonly}
Add just a predicate $C$ to the strict least fixed point language, allow the expanded schemes and impose the single equation $C=G(G(C))$ for the arithmetic table with $V=\bot$. This proves $\Con(\D)$. Alternatively one may impose $H(C)\inc C$ and one leastness instance for $H$ at $B=G(G(C))$.
\end{cor}
\begin{proof}
Both $G(C)$ and $G(G(C))$ use only strict binders over $C$. The equation gives the crossed pair needed by Lemma~\ref{p:slice}. The alternative axioms imply the equation by the argument of Lemma~\ref{p:crossed}, which uses only closure and the indicated instance. The remaining proof of Theorem~\ref{p:reflectD} uses expanded strict schemes only. Apply reflection to $\bot$. The extension is itself interpreted by \eqref{p:crossdef}.
\end{proof}

\topic{Nonderivability}
For a consistent recursively presented theory here, the usual second incompleteness argument applies intuitionistically. If $L\leftrightarrow\neg\Pr(\code L)$ is the diagonal sentence, the derivability conditions give $\Pr(\code L)\to\Pr(\code\bot)$ by producing inside provability both $\Pr(\code L)$ and its negation. Hence $\Con\to L$. A proof of consistency would yield $L$ and also $\Pr(\code L)$, a contradiction. Concatenation and checking of proof records give the derivability conditions over $\HA$. By Theorem~\ref{p:realization}, $\Sm$ therefore cannot prove $\Con(\D)$ if $\D$ is consistent. In ordinary external mathematics the standard numbers with actual extremal predicates give models of all the finite-derivation theories considered here.

\section{A direct proof of consistency and its iteration}\label{p:direct}

The preceding separation uses $\Con(\D)$. A reader interested in the sentence $\Con(\Sm)$ itself needs one more fact about proof codes. The theorem below gives it without the oracle argument used later for general end formulas. We will also use the extra uniformity to treat whole progressions of theories at once.

Call an arithmetical formula \emph{negative} here if it is built from primitive recursive atoms and $\bot$ by $\land,\to,\forall$. For a concrete coding only finitely many primitive recursive symbols are needed in each use of the argument. They may be treated as equations of primitive recursive terms in a conservative definitional extension. We use $S=\Sm$ in this section. Put
\[
  \mathcal E=\Smu(C)+\{\,C=G(G(C))\,\},
\]
with the full expanded schemes of Corollary~\ref{p:eqonly} and the table for $V=\bot$. The letter $C$ is an extra predicate constant. The interpretation in $\Pmu$ uses just the one definition in \eqref{p:crossdef}. Its numerical assertion of reflection for $\D$ already holds in $\mathcal E$, since the two equalities for $C$ and $G(C)$ are all the proof needs.

\begin{lem}[Proof codes for a fixed conclusion]\label{p:directcode}
Fix a formula $A(\vec x)$ of one of the following forms, where $H$ is negative and $R$ is primitive recursive.
\[
         H,\qquad H\to\forall u\,\exists v\,R(\vec x,u,v).
\]
There is a primitive recursive $g_A$ for which $\HA$ proves
\begin{equation}\label{p:codeonly}
  \Prf_S(p,\code{A(\dot{\vec x})})\ \to\
  \Prf_{\D}(g_A(p,\vec x),\code{A(\dot{\vec x})}).
\end{equation}
In particular the input proof may use arbitrary strict greatest fixed points even for $A=\bot$.
\end{lem}

\begin{proof}
We separate the construction of derivations with open assumptions from the fixed final inference. Use finite trees, or lists whose premise indices are less than the current index. We describe the records checked by arithmetic induction. Placeholders for predicate arguments in a record denote syntactic slots in a proof template. No variable ranging over sets is added to the verifying theory.

\topic{Formula records}
For each formula occurrence and its list of in-scope predicate letters, construct the code of its evidence formula, with fresh variables for indices. For the strict open letters also record $C,E_i$ of \eqref{p:factorform} and a proof of the equivalence there. At an atom these strings are fixed projections and equality proofs. Each connective builds the indicated formula from the child records and appends the proof using tags, pairing or the two clauses for $\Run$. At a binder use the code for the previously computed return relation $R_0$ and insert the finite-path template for $R_0^*$. A fresh slot $B$ gives a proof of closure and a proof of the appropriate extremality implication with test $B$ by Lemma~\ref{p:box}. To check the licence for $\Acc_{R_0}$ one checks that $R_0$ contains no designated letter. The induction giving the formula records proves exactly this syntactic invariant. For a substitution encountered at a proof rule, generate the two specialization implications by structural recursion on the formula before substitution. At a binder instantiate each extremality template at the other solution, using the child implications at the common trial. This procedure only substitutes finite strings into previously constructed derivations.

\topic{Transport records}
Record a program index and a derivation of the map assertion of Lemma~\ref{p:map} from the map assertions for the active letters. Product, sum, abstraction and application use fixed proof templates for the finite computation predicate. At a binder the operation on indices in \eqref{p:recmap} consists of specialization followed by delaying a computation. Its finite simulation identities are instances of the index lemma preceding Lemma~\ref{p:map}. Insert the already computed derivation for the body at the displayed auxiliary predicate $Q$, then the closure or post-fixity derivation and the extremality record. This step does not run the program at the generated index.

\topic{Deduction records}
For a proof line $\Gamma\vdash B$, store its ordered free variables, an environment index $e$ and a derivation in $\D$ of the universal closure of
\[
    \bigwedge_{j<|\Gamma|} r_j\V\Gamma_j
        \ \longrightarrow\
    \Run(e,\seq{\vec x,\vec r},\lambda v.\ v\V B).
\]
Here the finite conjunction and the variables are part of the output syntax. At each inference insert the derivations for its premises, renamed to a common environment, and concatenate the rule verification of Theorem~\ref{p:realization}. For number induction the target induction formula is the displayed computation assertion for the varying number. For a Park instance the extra records required are the specialization at the proposed invariant and the map for the body. The auxiliary predicate for the leastness step contains a computation assertion and the one for greatestness an existential graph. Both are legitimate $\D$ tests by the formula records. For a proof from the empty context a projection gives $\exists v\,(v\V B)$.

\topic{Verification and read-back}
The traversals just described are primitive recursions on lists of strings, also when a premise string is copied several times. A renaming chooses consecutive fresh indices above all indices in the current record. Splicing shifts premise indices by the length of the existing list. The arithmetic verification of a splice checks the old prefix, the shifted block and equality of the connecting formula codes. Substitution is verified by induction on a template, using freshening before descending under a binder. Thus induction on subformula trees proves the stated record invariants, followed by induction on lines for the deduction records. All tests are tests of finite syntax. We need no arithmetical definition of the truth of an arbitrary conclusion of a generated proof.

For each fixed $H$ we have two fixed derivations in $\D$,
\[
            (v\V H)\to H,\qquad H\to (k_H\V H).
\]
The index $k_H$ is constant in the number parameters. Use $0$ at atoms, pair at conjunction and return the indicated constant at a universal. At $B\to D$ read a given argument by the first implication for $B$ and return $k_D$. Conversely, given $B$, feed $k_B$ to the supplied program and read its result by the first implication for $D$. This proves both implications together. For the second form of $A$ feed $k_H$ and the arbitrary number $u$ successively to the evidence, and project the witness and atomic test. Appending this fixed derivation, instantiated at the numeral parameters, finishes \eqref{p:codeonly}. For falsity the last inference just removes $\exists v\,(v\V\bot)$.
\end{proof}

\begin{thm}[Numerical reflection from one equation]\label{p:directthm}
For every pattern of Lemma~\ref{p:directcode},
\[
        \mathcal E\vdash\forall\vec x\,
       \big(\Pr_S(\code{A(\dot{\vec x})})\to A(\vec x)\big).
\]
In particular $\Pmu\vdash\Con(\Sm)$, whereas $\Sm\nvdash\Con(\Sm)$ if $\Sm$ is consistent.
\end{thm}
\begin{proof}
Apply reflection for $\D$ to the output of \eqref{p:codeonly}. The formula pattern is fixed, so the disquotation proof in Theorem~\ref{p:reflectD} applies uniformly after evaluation of the numeral terms. Use $A=\bot$ for consistency. The last assertion is the second incompleteness argument above.
\end{proof}

\subsection{All stages of a certified progression}

Passing from a fixed consistent theory to its consistency extension once is a special case. We can close under all consistency steps along every order for which the strict theory supplies a proof of induction. We state the result uniformly in the code of the order. The induction certificate is enough even if no proof of linearity is supplied.

Fix a universal primitive recursive computation test $J$ and write $E_e(b,a)$ for $\exists t\,J(e,b,a,t)$. A certificate $\mathrm{Cert}(p,e)$ means that $p$ proves, in $S[U]$ with a fresh predicate $U$,
\[
      \forall a\big(\forall b(E_e(b,a)\to U(b))\to U(a)\big)
                         \to\forall a\,U(a).
\]
For a uniform family of sentences $B(e,a)$ put
\[
 S_{e,a}=S+\{B(\bar e,\bar b):E_e(b,a)\},
 \qquad S_{e,*}=S+\{B(\bar e,\bar b):b\in\NN\}.
\]
In a proof from $S_{e,a}$ every extra axiom carries its index and an edge witness. We choose $B$ so that $\HA$ proves uniformly $B(e,a)\leftrightarrow\Con(S_{e,a})$.

Here is an explicit choice avoiding any recursion along an uncertified relation. Let $D(z,e,a,s)$ check a deduction of $\bot$ as above with the formula coded by $z$ in place of $B$. The checker performs only numeral substitution and the finite proof and edge tests. If $\delta(x)$ substitutes $\bar x$ into the first slot of the formula coded by $x$, take the code $h$ of
\[
             L(x,e,a)=\forall s\,\neg D(\delta(x),e,a,s).
\]
Then $B(e,a)=L(\bar h,e,a)$ is negative and $\delta(h)$ codes $B$. The starred proof checker dispenses with the edge witnesses. All these proof predicates have primitive recursive checking relations.

\begin{thm}[Reflection along certified progressions]\label{p:iter}
The single equation theory $\mathcal E$ proves the following statements with all displayed parameters universally closed.
\begin{align}
 &\big(\forall b(E_e(b,a)\to B(e,b))\big)\ \to\ B(e,a),\label{p:localiter}\\
 &\mathrm{Cert}(p,e)\ \to\ \forall a\, B(e,a),\label{p:alliter}\\
 &\mathrm{Cert}(p,e)\ \to\
   \big(\Pr_{S_{e,*}}(\code{A(\dot{\vec x})})\to A(\vec x)\big)
                        \label{p:rfiter}
\end{align}
for each fixed numerical $\Pi^0_2$ pattern $A$, including falsity.
\end{thm}

\begin{proof}
Write $H(e,a)=\forall b,t\,(J(e,b,a,t)\to B(e,b))$, which is negative. An $S_{e,a}$ proof of $\bot$ gives an $S$ proof of $H(\bar e,\bar a)\to\bot$. Replace each extra axiom by two universal instantiations and application to the proof of its true closed computation test. The uniform construction of these last proofs is by induction on the fixed primitive recursive test, with numeral proofs for the initial functions, composition by substitution and primitive recursion by a list of defining equations. Its syntactic correctness is provable in $\HA$. Theorem~\ref{p:directthm} reads the implication back. Assuming $H(e,a)$ therefore excludes every such proof, giving \eqref{p:localiter}.

Substitute $B(\bar e,-)$ for $U$ throughout the certified proof. Its arithmetic body adds no live predicate occurrence and leaves all strictness tests unchanged. Replace the antecedent of the progress implication by the equivalent $H$ using the elementary quantifier rules. The result is an $S$ proof of the negative formula
\[
          \forall a\,(H(\bar e,a)\to B(\bar e,a))\ \to\
                      \forall a\,B(\bar e,a).
\]
The operation on certificates is again checked by induction on their lines in $\HA$. Numerical reflection and \eqref{p:localiter} give \eqref{p:alliter}. Finally an $S_{e,*}$ proof of $A$ gives an $S$ proof of $(\forall a\,B(\bar e,a))\to A$ by the same replacement with the edge tests omitted. Apply the second form of Lemma~\ref{p:directcode} via Theorem~\ref{p:directthm}, followed by \eqref{p:alliter}.
\end{proof}

\begin{exm}[The first limit]\label{p:limitex}
Choose $E_e$ to be the ordinary ordering of the natural numbers. The extra axiom at index zero asserts consistency of $S$. At index one it asserts consistency after adjoining that first sentence. Continuing through all finite stages gives $S_{e,*}$. The theorem yields its consistency by a single argument with the number induction certificate for $<$. For a proof of induction on a longer recursive order the very same checker and equation apply.
\end{exm}

\subsection{Iterating numerical reflection instead of consistency}\label{p:strongstep}

The consistency sentence at stage $a$ rules out one kind of bad proof. We can replace it by the assertion that every program proved total at that stage actually terminates. The next observation is what permits this assertion to occur in an assumption of the translated proof, not only in its conclusion.

\begin{dfn}
Let $\mathcal R$ be the class generated from primitive recursive atoms, $\bot$ and formulas $\exists s\,T(\vec x,s)$ with primitive recursive $T$, by $\land,\to,\forall$. Keep the choice of base symbols finite in each formula. A primitive recursive atom is read as equality of terms for the fixed functions in use. Equivalently, compile its defining primitive recursions into arithmetic first. Their computation graphs have uniform evidence on true instances by induction on the recursion parameter, and evidence gives the asserted values by projection and uniqueness. Write
\[
  \operatorname{Tot}(j)=\forall x\,\exists s\,\operatorname{Halt}(j,x,s),
\]
where the last predicate checks a finite terminating computation. In particular $\operatorname{Tot}(j)$ belongs to $\mathcal R$.
\end{dfn}

\begin{lem}[Allowing search in the antecedent]\label{p:search}
The proof-code transformation \eqref{p:codeonly} and Theorem~\ref{p:directthm} hold for every fixed $A\in\mathcal R$.
\end{lem}
\begin{proof}
For each $F(\vec x)\in\mathcal R$ construct an index $c_F$ with two derivations, already in $\HA$,
\[
 (r\V F)\to F,\qquad
 F\to\Run(c_F,\vec x,\lambda r.\,r\V F).
\]
The right-hand side permits the computation to be partial when $F$ is false. At a search atom $\exists s\,T$ try successive $s$ until the first success, then pair $s$ with zero. Given any witness, induction up to it verifies termination. Projection gives the other implication. At ordinary atoms and falsity return zero, and at conjunction run both searches and pair the results. At $\forall x\,G$ return the index of the computation for $G$ specialized at the other parameters. In the converse direction apply the given index to each $x$ and read the output.

At $G\to H$ return an index ignoring its input and running the computation for $H$ with the current parameters. Producing the index is total. If $G\to H$ holds and an input realizes $G$, the first induction assertion gives $G$, so $H$ holds and the computation terminates correctly. Conversely if $G$ holds then $c_G$ terminates with suitable evidence. Applying the realizer of the implication to that evidence gives evidence for $H$, which yields $H$. This proves both induction assertions. The first is a fixed read-back derivation for the conclusion of the proof-code construction, and the rest of that construction is unchanged.
\end{proof}

Define simultaneously by the numeral diagonal construction above
\begin{align}
  T_{e,a}&=S+\{\,F(\bar e,\bar b):E_e(b,a)\,\}, \notag\\
  F(e,a)&\longleftrightarrow
    \forall j,p\,\bigl(
       \Prf_{T_{e,a}}(p,\code{\operatorname{Tot}(\dot j)})
         \to\operatorname{Tot}(j)\bigr). \label{p:Fstep}
\end{align}
Specifically use a checker with the code of the extra axiom template as an additional input, substitute $\delta(x)$ for that input and then substitute the code of the resulting formula for $x$. This gives the equivalence in $\HA$, uniformly in both parameters. The resulting formula belongs to $\mathcal R$. Write $T_{e,*}$ for $S$ with all the $F(\bar e,\bar b)$ added. The step is a single version of numerical $\Pi^0_2$ reflection. For a fixed primitive recursive test $R(\vec z,x,y)$ compile a machine searching for the first $y$ passing the test. In $\HA$ its totality is equivalent to $\forall x\,\exists y\,R(\vec z,x,y)$, uniformly in the parameters. The equivalence converts proofs by a fixed template. Hence \eqref{p:Fstep} also gives reflection for each such fixed matrix.

\begin{thm}[One axiom for all certified numerical progressions]\label{p:allnumerical}
Put
\[
 K=\forall e,p\,\bigl(\mathrm{Cert}(p,e)\to\forall a\,F(e,a)\bigr),
 \qquad T^\dagger=S+K.
\]
Then $\mathcal E$ proves $K$, and for every fixed $A\in\mathcal R$,
\[
       \mathcal E\vdash\forall\vec x\,
       \bigl(\Pr_{T^\dagger}(\code{A(\dot{\vec x})})\to A(\vec x)\bigr).
\]
In particular $\mathcal E$ proves $\Con(T^\dagger)$. Every $T_{e,*}$ with an actual certificate has its theorems in $T^\dagger$.
\end{thm}
\begin{proof}
Write $H_F(e,a)=\forall b,t\,(J(e,b,a,t)\to F(e,b))$. A checked $T_{e,a}$ proof of $\operatorname{Tot}(\bar j)$ gives a checked $S$ proof of
\[
               H_F(\bar e,\bar a)\to\operatorname{Tot}(\bar j).
\]
The replacement of axiom lines is precisely the one in Theorem~\ref{p:iter}. This time the resulting implication belongs to $\mathcal R$ and need not be negative. Lemma~\ref{p:search} gives its conclusion under $H_F(e,a)$, uniformly in $j$. Thus \eqref{p:Fstep} gives $H_F(e,a)\to F(e,a)$. In the certificate proof substitute $F(\bar e,-)$ for $U$. The resulting induction formula with premise $\forall a\,(H_F(\bar e,a)\to F(\bar e,a))$ also belongs to $\mathcal R$. A second application of the lemma proves $K$. This is a single proof with $e,p$ free until the final universal introductions.

Finally $K$ itself is in $\mathcal R$. Transform a proof from $T^\dagger$ into an $S$ proof of $K\to A$ and apply the lemma once more. This yields reflection, including the case $A=\bot$. For an actual certificate the true primitive recursive certificate test has an $\HA$ proof at its numerals. Instantiation of $K$ therefore supplies every extra axiom of $T_{e,*}$.
\end{proof}

\begin{cor}[A common dominating function]\label{p:dominates}
There is one $\mathcal E$-provably total recursive function which eventually strictly dominates every numerical function provably total in any of the certified $T_{e,*}$.
\end{cor}
\begin{proof}
On input $n$ inspect $j,p\le n$. For each pair passing the $T^\dagger$ proof test for $\operatorname{Tot}(\bar j)$, run machine $j$ at $n$. Return one plus the largest output, including zero as a default. The theorem with the fixed pattern $\operatorname{Tot}(j)$ proves termination of every required run. Induction on the finite list proves termination of the whole computation inside $\mathcal E$. If $j$ represents a function in a certified progression, choose the resulting $T^\dagger$ proof $p$ of its totality. For all $n\ge\max(j,p)$ its value is among those strictly exceeded. The external assertion uses the standard numbers with the extremal interpretation of the fixed points. In particular the equation for $C$ is satisfied there by \eqref{p:crossdef}.
\end{proof}

The certificate in these results is an induction proof in $S[U]$. No quantification over all true well-orders, or claim of reflection for formulas outside the specified class, is needed.

\section{Transfinite induction}\label{p:ord}

Consistency strength alone does not give the ordinal comparison used here. We explicitly construct a recursive order by summing the orders certified in a weaker theory.

\begin{dfn}\label{p:orddef}
Let $E_e(y,x)\equiv\exists s\,J(e,y,x,s)$ be a universal enumeration of computably enumerable binary relations with primitive recursive computation test $J$. Let $\LO$ express irreflexivity, transitivity and comparability of distinct numbers. Write
\[
 \prg_E(U)=\forall x\bigl((\forall y\,(E(y,x)\to U(y)))\to U(x)\bigr),\quad
 \TI_E(U)=\prg_E(U)\to\forall x\,U(x).
\]
Our ordinal is
\[
 \ord(T)=\sup\{\,\ot(E_e):T[U]\vdash\LO(E_e)\land\TI_{E_e}(U)\,\}.
\]
\end{dfn}

The external standard models allow arbitrary interpretations of $U$, so all orders counted here are well-orders. A computably enumerable strict linear order is recursive by simultaneous search for the comparison of two distinct arguments in either direction.

\begin{lem}[Recovering progress]\label{p:prog}
If $\Sm[U]$ proves $\LO(E_e)\land\TI_{E_e}(U)$, so does $\D[U]$.
\end{lem}
\begin{proof}
An actual witness of $E_e(y,x)$ gives evidence for it, and evidence gives an actual witness. The realizers of the order axioms thus give the axioms themselves by applying them to evidence for the given comparisons and reading the output tag where needed. Assume $\prg_{E_e}(U)$. An index realizing $\forall y(E_e(y,x)\to U(y))$ yields that statement. To see this, supply evidence for any actual edge and use the atomic clause for $U$. Therefore $U(x)$ follows. The constant index returning, at every $x$, a function constantly $0$ realizes progress, since an index for $U(x)$ has no further obligations once $U(x)$ holds. Applying the realizer of $\TI$ to this progress index gives $\forall x\,U(x)$. Theorem~\ref{p:realization} justifies all these steps inside $\D[U]$.
\end{proof}

\begin{lem}[Sum of certified orders]\label{p:sum}
Suppose $T'$ proves parameterized compositional reflection for $T[U]$ as in Theorem~\ref{p:reflectD} (and later Theorem~\ref{p:reflB}), with the same argument available in the presence of a fresh external predicate. Then $\ord(T)<\ord(T')$.
\end{lem}
\begin{proof}
For $i=\seq{p,e}$ let $P_i=E_e$ when $p$ certifies the sentence of Definition~\ref{p:orddef} with index $e$, and let $P_i$ be ordinary $<$ otherwise. The selection test is primitive recursive. For any one fixed $V(i,x)$, reflection with $U$ interpreted by $V(i,-)$ gives a single proof of
\[
           \forall i\ \big(\LO(P_i)\land\TI_{P_i}(V(i,-))\big).
\]
Only a fixed formula template with a varying numeral occurs. The value of the numeral is computed by number induction, so the use of disquotation here is uniform in $e$. The invalid codes use ordinary number induction.

Order pairs $(i,x)$ first by $i$ and then by $P_i$ in each block. Follow this sum by one copy of $\omega$, coding the main sum on the even numbers and the final block on the odd numbers. The resulting relation $E_*$ is computably enumerable, with the case definition verified in $\HA$ at a fixed program index. Linearity follows from the uniform statement. To prove $\TI_{E_*}(U)$ assume progress. By ordinary induction on $i$ suppose all earlier blocks have been established. The slice $V(i,x)=U(2\seq{i,x})$ is now progressive for $P_i$. The uniform statement supplies the entire block. Number induction finishes the last copy of $\omega$. The type of the sum before that copy is at least the supremum for $T$. Appending the copy makes the inequality strict.
\end{proof}

\begin{cor}[Ordinal separation]\label{p:ordfirst}
$\ord(\D)=\ord(\Smu)=\ord(\Sm)<\ord(\Pmu)$.
\end{cor}
\begin{proof}
Use Lemma~\ref{p:prog} for the first comparisons. Apply Lemma~\ref{p:sum} to the parameterized reflection of Theorem~\ref{p:reflectD} for strict inequality. The final comparison with $\Pm$ in Corollary~\ref{p:equalTI} will use a separate argument about negative translations.
\end{proof}
\section{Failure of elimination and the cost of common theorems}\label{p:firstspeed}
Even a successful conservation argument for sentences would not automatically answer the question about replacing a predicate. We now exhibit a single predicate that defeats every strict replacement, even when equivalence may be proved in the full positive mixed theory. In this section we work in the ordinary standard model with actual extremal solutions. Write $\Vert A\Vert$ for the set of number realizers from Section~\ref{p:real}.
\begin{prop}[The small truth predicate itself]\label{p:small}
The particular $\Tr_\bot$ from Section~\ref{p:cross}, with its arguments paired, is not provably equivalent in $\Pm$ to any unary $\Sm$ formula.
\end{prop}
\begin{proof}
We need a translation inside $\D$ whose support, meaning existence of a number realizer, agrees with Boolean truth. Translate arithmetic atoms, conjunction, implication and universals identically, translating subformulas recursively. Replace $B\lor C$ by $\neg(\neg B^\circ\land\neg C^\circ)$, $\exists x\,B$ by $\neg\forall x\neg B^\circ$, and $\Acc_R$ by $\Acc_{R^\circ}$. An induction gives uniform evidence on true instances. In the disjunction and existential cases the outside negation has every index if its argument has no realizer, and has none otherwise. Thus the encoded alternatives have their classical meanings. At a conjunction use pairing and at a universal return the fixed code for the body. For an implication use the constant program for the consequent whenever the implication holds. In the converse direction a realizer of the implication maps evidence of a true antecedent to evidence of the consequent. At accessibility fix a program $k$ with
\[
                   ((k\ap0)\ap b)\ap r=k
\]
for all $b,r$, all intermediate applications terminating. This is obtained by the index construction of Section~\ref{p:real} with the recursive index returned as data. By well-founded induction $k$ realizes $\Acc_{R^\circ}(a)$ at every $a\in\Acc_R$. Indeed an $r$ realizing the translated edge exists only for a true edge. Conversely the relation $\{(a,e):a\in\Acc_R\}$ is pre-fixed for the realized operator. For each actual edge, feed it the available realizer of the translated edge to get membership of the successor. This proves $\Vert B^\circ\Vert\ne\varnothing$ exactly when $B$ is classically true for every $\D$ formula $B$.

List the $\Sm$ formulas $A_n(x)$ with default $\bot$. By Lemma~\ref{p:factor} compute a $\D$ formula $B_n(x)$ for $\exists e\,(e\V A_n(x))$. Let $r(n)$ be the code of $\neg B_n^\circ$. All the finite syntactic transformations here can be made primitive recursive by recursion over coded trees, using numerical state tags for tuples and a fixed template for finite paths. Define $D(n)=\Tr_\bot(r(n),\eta_n)$. For each standard $n$, evaluation of the code and disquotation give a proof of
$D(\bar n)\leftrightarrow\neg B_n^\circ(\bar n)$ in $\Pmu$. Hence
\[
 \Vert D(\bar n)\Vert\ne\varnothing
 \quad\Longleftrightarrow\quad \Vert A_n(\bar n)\Vert=\varnothing.
\]
If $\Tr_\bot$ had a provably equivalent strict definition, substituting the numerical codes would give one for $D$, contradicting the instance at its own index. This argument uses disquotation one fixed numeral at a time.
\end{proof}

\subsection{The cost on common theorems}\label{p:speed}

Failure of elimination admits a quantitative refinement. The argument uses the self-reference behind nonrecursive speed-up \cite{EM}. We include a two-sided estimate to make the description-length convention explicit.

\begin{dfn}\label{p:length}
Fix finite proof alphabets with fully written conclusions. Write $\ell_T(A)$ for minimum proof length, measured in symbols. Allow binary numerals of length $O(\log(n+2))$, for example by iterating the two unary term operations $x\mapsto 2x$ and $x\mapsto 2x+1$ using multiplication by the fixed numeral two. Let $\mathrm{BB}(n)$ be the maximum blank-input running time of a halting binary program of length at most $n$, with empty maximum zero. Use a fixed deterministic universal programming convention allowing a fixed interpreter with literal data $w$ in at most $c|w|+c$ bits. An explicit convention is a fixed machine prefix followed by a doubled-bit literal and an end marker. The language permits dummy steps and simulation of its own programs. A program as a number is its binary string with a leading marker.

For a stronger system $V$ and a comparison system $W$ containing $\HA$ put
\[
 g_{V,W}(n)=\max\bigl(\{0\}\cup
 \{\ell_W(A):\, \HA\vdash A,\ A\text{ is }\Pi^0_1,\ \ell_V(A)\le n\}\bigr).
\]
We assume decidable proof checks, and use the same end-formula syntax in both systems.
\end{dfn}

\begin{thm}[Busy Beaver bounds]\label{p:bb}
Suppose $V$ proves a fixed universal sentence $\forall p\,\neg B(p)$ with primitive recursive $B$, and $W$ does not. Suppose both extend $\HA$ and use the conventions above. There are constants $a,b\geq1$ such that
\begin{equation}\label{p:bbineq}
    \mathrm{BB}(n)\ \leq\ g_{V,W}(an+a),
    \qquad
    g_{V,W}(n)\ \leq\ \mathrm{BB}(bn+b).
\end{equation}
The same bounds hold if the condition $\HA\vdash A$ is weakened to $W\vdash A$.
\end{thm}
\begin{proof}
Let $H_1(i,s)$ check that $s$ witnesses a run of program $i$ on the numerical input $i$ ending with output $1$. Set
\[
         A_i=\forall p,s\,\bigl(B(p)\to\neg H_1(\bar i,s)\bigr).
\]
A fixed $V$ proof of $\forall p\neg B(p)$ gives $V$ proofs of $A_i$ with length linear in the binary length of $i$, since the index occurs in a fixed proof template. If program $i$ on $i$ returns $1$, then $W$ cannot prove $A_i$ because the finite run is verifiable in $\HA$ and would yield $\forall p\neg B(p)$. If it returns $0$, then $\HA$ proves $A_i$ by verifying that run and determinism.

Given a blank-input program $w$, compile a program of index $i_w$ which on input $j$ proceeds in stages $s=0,1,\ldots$. At stage $s$ first check every string of length at most $s$ for being a $W$ proof of $A_j$. If a proof is found, return $1$. Otherwise test whether $w$ has halted by step $s$ and, if so, return $0$. Each stage is finite. The compiler hardwires only $w$ and fixed routines. The input $j$, not a built-in self-description, supplies the subscript of the sentence.

Suppose $w$ halts at time $t$. Run the compiled program on $j=i_w$. It must terminate by stage $t$. It cannot return $1$ because the very proof detected would then be impossible by the preceding paragraph. Thus it returns $0$, $\HA\vdash A_{i_w}$, and there is no $W$ proof of length at most $t$. Taking a halting $w$ of maximal time at length $n$ proves the first inequality after adjusting the compiler constant. The bound is on the stage inspected, so no estimate for the time spent inspecting proofs is needed.

For the other direction, hardwire the end formula of a $V$ proof of length at most $n$ into a program enumerating $W$ proofs in order of length. On finding the first proof of that conclusion, execute at least as many dummy steps as its length and halt. The program has length at most $bn+b$ and halts on every instance counted in the maximum. This gives the second inequality and also proves it for the enlarged collection.
\end{proof}

\begin{cor}\label{p:firstBB}
If $\D$ is consistent, the bounds of Theorem~\ref{p:bb} hold for $(V,W)=(\Pmu,\Sm)$ and also for $(\mathcal E,\Sm)$ under the same coding conventions.
\end{cor}
\begin{proof}
Use the contradiction-proof test for $\D$ and the separation in Section~\ref{p:cross}. If the shorter proof lengths admitted a recursive upper bound on the longer ones, the finite maximum of that bound up to the scaled input would majorize $\mathrm{BB}$ and decide halting.
\end{proof}
The same phenomenon for the shortest replacement \emph{formula}, with no charge for a proof of equivalence, is established in Theorem~\ref{p:formBB}.

\section{Two numerical comparisons}\label{p:earlyend}
For $n\ge1$ let $\ID_n$ be classical arithmetic with $n$ successive stages of positive arithmetical induction. The operators of a stage use the predicates completed at earlier stages, and full induction and leastness tests use the resulting language. Put $\ID_0=\PA$ and $\ID_{<\omega}=\bigcup_n\ID_n$. We use the equality of the arithmetical consequences of $\ID_{<\omega}$ and $\Ta$, as recalled in \cite[Theorem 6.1]{DM}.

\begin{lem}[Interpretation of the tree sorts]\label{p:treelemma}
The finite tree theory $\QT^i_{\Omega_n}$ of \cite{AT} has an interpretation over $\Smu$ preserving numerical arithmetic. Every $\Pi^0_2$ theorem of $\Ta$ is provable in $\Smu$.
\end{lem}
\begin{proof}
A finite $\Pi^0_2$ proof in the iterated theory uses some $\ID_n$. Apply Avigad and Towsner \cite[Theorem 6.1]{AT} to obtain the sentence in $\QT^i_{\Omega_n}$. We use their finite-iteration result as stated. The extension to several tree sorts is presented there by indicating the changes to the one-sort proof. Here are details of the remaining interpretation into $\Smu$.

Use partial equivalence relations on number indices, restricting quantifiers at each type $\tau$ to the self-related elements and interpreting equality by the relation $\sim_\tau$. For $\Omega_0=\NN$ take equality, and for products compare both projections. For a function type take $\Phi_{\sim_\rho,\sim_\tau}$, where
\[
 \Phi_{R,X}(e,f)=\forall u,v\bigl(R(u,v)\to
    \exists c,d\,(\Ev(e,u,c)\land\Ev(f,v,d)\land X(c,d))\bigr).
\]
With $R_j=\sim_{\Omega_j}$ use
\begin{equation}\label{p:treePER}
 R_{j+1}=\mu X(a,b).\bigl((a=b=0)\lor
 \exists e,f\,(a=e+1\land b=f+1\land\Phi_{R_j,X}(e,f))\bigr).
\end{equation}
The previous $R_j$ is fixed, and $X$ is strict. The notation $a=b=0$ abbreviates the conjunction of two equations.

Symmetry follows by induction on the defining relation, exchanging the arguments at the previous sort as well. For transitivity the induction predicate at $(a,b)$ is $\forall t\,(R_{j+1}(b,t)\to R_{j+1}(a,t))$. In the successor case use $R_j(u,u)$ from $R_j(u,w)$ to apply the hypothesis to the values of $e(u),f(u)$. Unfolding the second relation on $b,t$ gives related values of $f(u),g(w)$ where $t=g+1$. Determinism identifies the middle value. The function-type step uses exactly this middle-value argument with transitivity at the codomain. Symmetry and transitivity suffice to infer self-relatedness of both ends of a related pair.

The leaf is coded by $0$, a supremum by $e+1$, and its inverse by subtracting one at a positive code and returning the constant leaf family at zero. These respect the relations. A leaf test is decidable. For the tree induction axiom at a translated formula $A$ use as induction predicate in \eqref{p:treePER}
\[
 R_{j+1}(a,b)\land A(a)\land A(b).
\]
Closure gives the relation, and the hypotheses on each child pair at $(u,u)$ give both induction conclusions, first for $a$ and then for $b$.

For arbitrary result type $\tau$, initial value $z$ and step $g$, use a partial program
\[
 h_{z,g}(0)=z,\qquad
 h_{z,g}(e+1)\simeq g\ap\operatorname{index}(u\mapsto h_{z,g}(e\ap u)).
\]
The inner index is constructed before its body is executed. For related $z,z'$ and $g,g'$ induct on \eqref{p:treePER} to prove termination and relatedness of these two programs on related trees. The induction hypotheses are precisely what makes the two child-family indices related at $\Omega_j\to\tau$. Application of the related steps gives the desired outputs. If the step also takes the original subtrees, conjoin the tree relation to the induction predicate. Number recursion uses number induction. Application and specialization of program indices now give by term induction related, terminating values under related assignments. Formula induction gives invariance under replacement by related elements. This interprets the typed rules and preserves first-order arithmetic, proving both assertions with the cited reduction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p:joint}]
By Theorem~\ref{p:realization} it suffices for the strict upper bound to interpret $\D$ classically in $\ID_{<\omega}$. Each new accessibility binder is a positive arithmetical definition over the earlier ones. Put its outer parameters in extra coordinates retained at each recursive call. An invariant for one parameter slice can be extended by truth on all the other slices. Thus every finite derivation uses only finitely many stages and the extremality instances are available there. Lemma~\ref{p:treelemma} gives the reverse numerical inclusion.
For the unrestricted positive case, pass classically from $\Pm$ to $\mu\PA$ by dualizing $\nu$. Corollary~6.10 and Theorem~6.11 of \cite{CM} give the $\Delta^1_2$ interpretation of fixed formulas in $\Tb$, including nested fixed points. Comprehension then supplies the sets needed for the pre-fixed point interpretation and for testing it at each translated invariant, as explained immediately after that theorem. The reverse $\Pi^0_2$ inclusion is \cite[Theorem 7.4 and Proposition 7.5]{CD}.
\end{proof}

The only use of finite iteration in this proof is the passage from $\ID_n$ to the corresponding tree theory in the lower bound. Theorem 6.1 of \cite{AT} states the result for general $n$. The authors describe the changes from the one-sort proof and give a sketch at Lemma 6.4. The proof of the universal separation in Sections~\ref{p:systems}--\ref{p:firstspeed} is independent of this input.

\section{From one separation to a hierarchy}\label{p:more}
Suppose every definition used by a particular proof has been written out. To measure that proof it would be misleading to count every pair of nested binders. A call to an earlier completed relation cannot return to the current computation. We therefore count changes of sign only among mutually dependent binders. For example, $\mu X.(A\lor\mu Y.(B\land Y))$ with closed $A,B$ has independent components. For $\mu X.((\mu Y.(X\to Y))\to B)$ the inner call uses the outer variable. It changes sign on the way down and back. The two displayed operators happen to simplify for some choices of coefficients. Rank is a property of the displayed syntax.

The following statements specify the fragments and the comparison measures. All systems use full induction. Their detailed syntax is given in Sections~\ref{p:blocks} and \ref{p:translate}.
\begin{main}[Reflection by levels]\label{p:mainB}
For each external $d\geq1$ let $\Bi d$ be the intuitionistic theory of signed blocks of at most $d$ levels, and $\Bc d$ its classical counterpart (Section~\ref{p:blocks}). Then $\Bi{d+1}$ proves uniform compositional reflection for $\Bi d$ with a predicate parameter. The classical pair has the same property. In particular
\[
 \ord(\Bi d)<\ord(\Bi{d+1}),\qquad
 \ord(\Bc d)<\ord(\Bc{d+1}).
\]
For $\mu$ alone we have interpretations fixing arithmetic
\[
 \Bi d\ \longrightarrow\ \Hi d\ \longrightarrow\ \Bi{d+1}.
\]
The theories $\Hi d$ bound the number of runs of like-signed binders on a chain inside a recursive component. The bound is reset on entering an independent component.
\end{main}

\begin{main}[Arithmetical hierarchy]\label{p:mainC}
Let $\Hm d$ count signs after taking the kind of binder into account, and let $\Rm d$ exempt wholly strict components from this bound (Definition~\ref{p:rank}). Then
\begin{align*}
 \Hi d &\twosame\Hm d\twosame\Rm d\twosame\Bc d,\\
 \ord(\Hi d)&=\ord(\Hm d)=\ord(\Rm d)=\ord(\Bc d)<\ord(\Hi{d+1}),\\
 \Hi{d+1}&\vdash\Con(\Bc d),\qquad
 \Rm d\nvdash\Con(\Bc d)\quad\text{if $\Bc d$ is consistent}.
\end{align*}
The same separation holds if the upper system allows only $d+1$ nested binders per recursive component, counting even consecutive binders of like sign. The strict lower endpoint and the unrestricted upper endpoint satisfy
\[
 \Sm\twosame\Rm 1\twosame\CA1,\qquad
 \Pmu\twosame\Pm\twosame\CA2 .
\]
\end{main}

Theorem~\ref{p:occ} gives the same numerical and ordinal hierarchy even with a single recursive reference per binder. It identifies exactly the cost of non-strict returns through a different binder. For definability by the existence of a number realizer, Theorem~\ref{p:exactO} gives the exact hierarchy by the total number of non-strict references. A final application, Theorem~\ref{p:circle}, extends the finite-rank comparisons to intuitionistic circular proofs, with arbitrary alternation still allowed in strictly positive components. This application uses the internal comparison construction in the companion paper \cite{Mix}. The earlier results are independent of that application. The signed hierarchy is useful even without the endpoint identifications. It gives an elementary syntactic route to successive consistency statements. Section~\ref{p:diag} also separates the levels by predicates. The results concern deductive systems with a specified induction scheme. They imply no inconsistency of an implementation of inductive data types. The distinctions between the two measures of level and between classical and intuitionistic reflection are recorded in Section~\ref{p:limits}.
\section{Signed systems of equations}\label{p:blocks}

The two-copy construction extends to an arbitrary finite number of levels. We first specify a language in which the number of levels is visible in the syntax. This avoids having to formalize a metatheorem about arbitrary nested formulas inside a weak fragment.

\subsection{One block at a time}

Fix $m\geq1$. A block has predicates $X_0,\ldots,X_{m-1}$, each ranging over number states. Index $i$ has sign $(-1)^i$. Write $j\perp i$ for opposite parity and $k\parallel i$ for like parity. In a row at $i$, let $j$ range over $\{j<m:j\perp i\}\cup\{*\}$, and $k$ over $\{k<m:k\parallel i\}\cup\{*\}$. Impose in addition
\begin{equation}\label{p:step}
 \text{every numerical endpoint of row $i$ is at most $i+1$.}
\end{equation}
Thus one can refer to any earlier level but enter a deeper one only through its first level. A tuple $D$ of \emph{coefficients} consists of formulas $E_i(x,a)$, $R_{ijk}(x,a,t,u,v)$ and $O(u)$. They may share additional parameters. Put $L_j=X_j$ for numerical $j$ and $L_*=O$. The rows are
\begin{equation}\label{p:row}
 \begin{split}
 F_i[D](\vec X)(x)=\exists a\,\bigg(&E_i(x,a)\ \land\\[-4pt]
  &\bigwedge_{j,k}\forall t,u,v\,
  \big(R_{ijk}(x,a,t,u,v)\to(L_j(u)\to L_k(v))\big)\bigg).
 \end{split}
\end{equation}
The extra number $t$ distinguishes tests with identical endpoints. Each row is monotone in same-sign inputs and antitone in opposite-sign inputs. A sign controls variance only. Every individual extremum taken below is a \emph{least} fixed point in the ordinary inclusion order, also at odd indices.

\begin{dfn}[The theories $\Bi d$ and $\Bc d$]\label{p:B}
Close the arithmetic language under the connectives, number quantifiers and the constructors $\WI_m[D](z)$ for $1\leq m\leq d$ with previously constructed coefficients. The local argument places in the coefficients are bound and the outside parameters are retained. The value of $\WI_m$ is the first coordinate in the following recursion on $m$.
\begin{align}
 V(A)&=\Sol_{m-1}(D\mid A),\qquad f(A)=F_0[D](A,V(A)),\label{p:tail}\\
 U_0&=\WI_m[D]=\mu A.f(A),\qquad
 \Sol_m(D)=(U_0,V(U_0)).\label{p:sol}
\end{align}
The empty tuple is the zero-level solution. The data $D\mid A$ delete row $0$ and use $A$ for calls to that row. The axioms for $\WI_m$ are $f(U_0)\inc U_0$ and $(f(A)\inc A)\to U_0\inc A$ for every formula $A$ of the language, with all additional parameters. Include full number induction. Use intuitionistic logic for $\Bi d$ and classical logic for $\Bc d$.
\end{dfn}

Here is an explicit convention making \eqref{p:tail} a first-order abbreviation. Replace $O$ by the tagged union sending $\seq{0,u}$ to $O(u)$ and $\seq{1,u}$ to $A(u)$. Replace a call to $*$ or $0$ by a call to the new $*$ with the appropriate tag, and decrease each other index by one. In $R'$ let the new test identifier record the old tuple $(j,k,t,u,v)$, require the correctly transformed endpoints and check the old $R$. Unused test identifiers have guard $\bot$. Preserve $E$ on the retained rows. Checking legal tuples and unpacking them proves the new rows equal the old ones with $X_0=A$. This uses decidability of tags alone. The same construction supplies a finite family of coefficient oracles by disjoint coding. Thus even the axioms containing $V(A)$ have finite, effectively given syntax. Only the integer $d$ is fixed externally.

\begin{exm}\label{p:rowexample}
A single level suffices for $\Acc_R$. Take one enabled action, a test for each edge $xRy$ with antecedent $O(0)=\top$ and consequent $X_0(y)$. The guard is $R(x,y)$. At two levels one can also require $X_1(u)\to X_0(v)$ in row $0$ and $X_0(u)\to X_1(v)$ in row $1$. These are exactly the directions needed by the two copies in Section~\ref{p:cross}.
\end{exm}

\subsection{Operations on blocks inside the theory}

We record explicitly the internal calculations with \eqref{p:tail}. They apply uniformly to coefficients with number parameters. No comprehension for a sequence of predicates depending on those parameters is required.

\begin{lem}[Signed comparison]\label{p:variance}
If a parameter change increases the even rows and decreases the odd rows at every fixed tuple of inputs, then the solutions change in the same directions. The assertion holds with all inequalities reversed. In particular $f$ in \eqref{p:tail} is monotone, the displayed solutions satisfy their equations, and equivalent coefficients give equivalent solutions.
\end{lem}
\begin{proof}
Induct on $m$, proving both directions. For a fixed $A$ the comparison of the tail reverses the indexing of signs and is available by induction. Increasing $A$ likewise decreases the old odd coordinates and increases the old even coordinates in the tail. Thus the effective first row is monotone and increases under the indicated parameter change. Its least fixed point increases by testing the old pre-fixed point rule on the new solution. The remaining comparisons follow by changing the coefficients and then the first coordinate. Interchanging the two systems proves the reverse version. Monotonicity and the two rules give equality with the effective first row, and induction gives the tail equations.
\end{proof}

States at a level may be split into finitely many sorts, or indexed by a number, using tags. In restrictions below the domain of a sort is a decidable set of codes. We can keep the original universe, force unused states to be false by disabling their actions, and replace calls across a prescribed boundary by coefficients.

\begin{lem}[Restriction and substitution of solutions]\label{p:tri}
Partition each level into $A_i$ and $B_i$. Suppose the equations at $A$ use only $A$ states, in the sense that their values are provably independent of all $B$ inputs. Then the solution restricted to $A$ is the solution on $A$ alone. The restriction to $B$ is the solution of its rows with the solved $A$ states substituted as coefficients. In particular the solution of any definable disjoint family restricts to its individual members. Empty levels at the beginning or end can be discarded.
\end{lem}
\begin{proof}
For one level the effective map on the two parts has the form $(g(a),h(a,b))$. The pair
\[
 a_*=\mu a.g(a),\qquad b_*=\mu b.h(a_*,b)
\]
is fixed. For any pre-fixed pair $(a,b)$ we get $a_*\inc a$, so $h(a_*,b)\inc h(a,b)\inc b$. Hence $b_*\inc b$. This proves the claim without any set quantification.

For more levels freeze the top pair $(a,b)$. By induction the tail on $A$ depends only on $a$, and the tail on $B$ is computed with that $A$ tail fixed. Consequently the effective first row is triangular as above. Monotonicity in the whole top pair follows from Lemma~\ref{p:variance}. First solve for $a_*$, which fixes the complete $A$ solution including its tail. The effective row $h(a_*,-)$ is now exactly the top equation in the remaining problem with this solution substituted. The one-level argument and the induction hypothesis give the result. For a disjoint family fix one index as a parameter. Empty end levels contribute no calls and can be removed by \eqref{p:tail}, since shifting all remaining indices together preserves relative parity.
\end{proof}

\begin{lem}[Splitting the first level]\label{p:split}
Partition a first level into two sorts $a,b$ with either direction of dependency allowed. After solving all later levels with $a,b$ frozen, denote the effective rows by $g(a,b),h(a,b)$. One may solve $b$ with $a$ fixed, substitute its value in $g$, and take the least fixed point in $a$. The reverse order works as well. If the sort $b$ consists of auxiliary equations depending on $a$ but not on $b$ after the tail has been solved, this step simply substitutes the expressions for $b$.
\end{lem}
\begin{proof}
With $b(a)=\mu b.h(a,b)$ monotone in $a$, the candidate pair is
\[
   a_*=\mu a.g(a,b(a)),\qquad b_*=b(a_*).
\]
For a pre-fixed pair $(a,b)$, $b(a)\inc b$, hence $g(a,b(a))\inc a$ and $a_*\inc a$. Then $b_*\inc b$. The equations hold by construction. In the block language $b(a)$ is computed by masking $a$ and installing its supplied values at the boundary, retaining all later levels. To avoid presupposing existence of the isolated $a_*$, start from the simultaneous solution $(a_0,b_0)$. We have $b(a_0)\inc b_0$, and $(a_0,b(a_0))$ is pre-fixed, giving equality. If $g(a,b(a))\inc a$, the pair $(a,b(a))$ is pre-fixed, so $a_0\inc a$. Thus the projection itself supplies the claimed least point. This last argument is valid in the original bounded language.
\end{proof}

\topic{Elementary rows}
The following use of \eqref{p:row} will be convenient. A state may be a terminal coefficient, a pointer to a same-sign state, a conjunction or disjunction of such states, a universal or existential number choice among them, or an implication from an opposite-sign state to a same-sign state. Either endpoint of the implication may be a terminal. To implement an existential choice use the action $a$. To implement universal choice use the test identifier $t$. A positive requirement uses the terminal $\top$ as antecedent. A single implication is one test, and a terminal value can be the enabling condition for an action with no tests. All encoding predicates are fixed first-order formulas. This also implements any finite collection of these forms selected by decidable tags, with number arguments computed by arithmetic operations. A guard $P\to(Q\to R)$ with two live antecedents uses a same-level state for $Q\to R$. If only the original row reads this state, the later-level problems are independent of its tentative value. Lemma~\ref{p:split} eliminates it at that level. In applying this observation to a later level we first freeze all earlier coordinates.

\section{One more level defines truth}\label{p:truthB}

\begin{thm}[Successor reflection]\label{p:reflB}
Fix $d\geq1$ externally. In $\Bi{d+1}$, for each fixed target interpretation $V$ of $U$, there is a formula $\Tr^d_V$ satisfying the uniform compositional clauses for $\Bi d[U]$ and
\[
  \forall p,c,\eta\,(\Prf_{\Bi d[U]}(p,c)\to\Tr^d_V(c,\eta)).
\]
In $\Bc{d+1}$ the same construction works for $\Bc d[U]$. With $V=\bot$ one block of $d+1$ levels with arithmetic coefficients defines the truth predicate.
\end{thm}

\begin{proof}
We construct a single system of the form \eqref{p:row}. It has formula states $s_\epsilon(c,\eta)$, with $\epsilon=0,1$, placed at level $\epsilon$. The two copies aim at the \emph{same} truth value, with opposite variance for references into them. They do not represent truth and falsity. We describe all its rows.

\topic{Logic}
Equality and falsity are terminals as in Section~\ref{p:cross}. The external atom reads $V$. At $\land,\lor,\forall,\exists$ follow the immediate subformula states in the same copy, updating assignments under quantifiers. At $B\to C$ the row is
\[
   s_{1-\epsilon}(B,\eta)\ \to\ s_\epsilon(C,\eta),
\]
where a state in a row denotes the input variable of its level at that state.

\topic{Block calls}
For $c=\WI_m[D](z)$ and $\epsilon\in\{0,1\}$ create a private family
\[
 b_{\epsilon,i}(c,\eta,x),\qquad 0\leq i<m,
 \quad\text{at level }\epsilon+i.
\]
Only the original environment is stored in the parameter $\eta$. Variable values $x,a,t,u,v$ are supplied at the row where they are needed. The formula state points to $b_{\epsilon,0}(c,\eta,z^\eta)$. Put $\delta=(i+\epsilon)\bmod 2$. At $b_{\epsilon,i}$ use the following expansion of \eqref{p:row}.
\begin{equation}\label{p:meta}
 \exists a\,\left(
  s_\delta(E_i,\eta_{x,a})\land
  \bigwedge_{j,k}\forall t,u,v\,
  \bigl(s_{1-\delta}(R_{ijk},\eta_{x,a,t,u,v})\to h_{\epsilon,i,j,k}(c,\eta,u,v)\bigr)
 \right).
\end{equation}
The subscripts on $\eta$ set the designated argument slots of the indicated coefficient. The auxiliary $h$ has level $\epsilon+i$. Its row is the implication in this table.
\[
\begin{array}{c|cc}
 &\text{numerical endpoint}& *\\
\hline
 \text{antecedent}& b_{\epsilon,j}(c,\eta,u)&s_{1-\delta}(O,\eta_u)\\
 \text{consequent}& b_{\epsilon,k}(c,\eta,v)&s_\delta(O,\eta_v).
\end{array}
\]
Thus every reference has the required parity. Condition \eqref{p:step} also holds. Calls to formula states always have index $0$ or $1$, and calls within a private family are shifted together. In \eqref{p:meta} the first conjunct is implemented by a separate mandatory test with true antecedent for the chosen $a$. The other tests range over $(j,k,t,u,v)$. The enabling and test guards of the global system only check addresses and tags. In particular no coded coefficient is evaluated by an arithmetic guard. Malformed states are disabled. Since $m\leq d$ the highest occupied level is $d$.

\topic{The two copies agree}
Work now in the target theory with the solved coordinates of this one system. Formula states of height less than $n$ and all their private states form a closed part. Closedness is a primitive recursive check on addresses. Lemma~\ref{p:tri} lets us treat these states as solved coefficients when examining a code of height $n$. For a fixed $c,\eta,\epsilon$ the private family depends only on itself and those lower states. The formula state reading the family is downstream of it. Apply Lemma~\ref{p:tri} again, mask all other states, and drop the unused end levels. For each level the $h$ rows can be substituted by Lemma~\ref{p:split}. Indeed no later row reads an $h$ at the frozen level. Eliminating the helpers from the innermost level outwards recovers \eqref{p:row} with the indicated lower formula values.

Induct on $n$, simultaneously for all assignments. If the two copies agree below $n$, then \eqref{p:meta} in either copy now has exactly the coefficients
\[
 D^{\Tr}=\bigl(\Tr(E_i,\eta_{x,a}),\
       \Tr(R_{ijk},\eta_{x,a,t,u,v}),\ \Tr(O,\eta_u)\bigr)
\]
where the displayed letters stand for the corresponding argument places. The relative order of the private levels in the two copies is identical. By signed comparison their first coordinates agree, and the common value for the formula is
\begin{equation}\label{p:truthWin}
  \Tr(\WI_m[D](z),\eta)\ \longleftrightarrow\ \WI_m[D^{\Tr}](z^\eta).
\end{equation}
At logical states agreement follows from the immediate children. This proves the claimed induction with $\Tr$ the value of the zero copy. All masking predicates used here are arithmetic in the indices and state codes. Only $m=1,\ldots,d$ occur in the verification, so the argument is a finite list of target derivations with free code and assignment variables.

\topic{The coded schemes}
Formula induction gives coincidence on free variables and the term substitution rule as in Theorem~\ref{p:reflectD}. The step for \eqref{p:truthWin} compares the coefficients pointwise at all their argument places and uses Lemma~\ref{p:variance}. We spell out the slightly different substitution needed for the induction axiom. If $B$ has code $b$ and designated input $x$, put $B^{\Tr}(a)=\Tr(b,\eta[x:=a])$. Then the translated coefficients of $D\mid B$ coincide with $D^{\Tr}\mid B^{\Tr}$. The new oracle is a disjoint tagged union, and the new test guard decodes a finite tuple, checks its transformed address and calls the old guard. Compositionality for these fixed arithmetic contexts and term substitution prove the assertion for variable codes. Iterating this calculation at most $m-1$ times shows that the truth of the expanded $f(B)$ from \eqref{p:tail} is exactly $f_{D^{\Tr}}(B^{\Tr})$. There is no induction here on the size of the expanded invariant.

Closure for the coded block now follows from closure of $\WI_m[D^{\Tr}]$. Its induction instance is justified by testing that same target block at $B^{\Tr}$. For the remaining proof rules use the derivation induction of Theorem~\ref{p:reflectD}. In the classical version the additional excluded-middle instances hold by classical logic on the truth formula. This proves reflection. Taking $V=\bot$ leaves only arithmetic data in the defining system.
\end{proof}

\begin{cor}\label{p:cond}
The theory $\Bi{d+1}$ proves $\Con(\Bi d)$ and $\Bc{d+1}$ proves $\Con(\Bc d)$. Both statements are uniform in codes of proofs at the fixed level. In each pair the first theory in the hierarchy is strictly weaker on universal arithmetical sentences, assuming its consistency.
\end{cor}

There is an important economy in the number of levels. The two copies of an $m$-level problem occupy $0,\ldots,m-1$ and $1,\ldots,m$. They share levels but have disjoint private state spaces. Assigning disjoint intervals of levels would only give a doubling bound.

\section{From nested syntax to blocks and back}\label{p:translate}

\subsection{The parameter being measured}

\begin{dfn}[Rank of a recursive component]\label{p:rank}
In the finite occurrence tree of a formula add an edge from each bound predicate occurrence to its binder. Term syntax is irrelevant here. Consider the strongly connected components of this graph, with edges directed from a connective or binder into its constituents. Give an occurrence its usual polarity in the entire formula. The \emph{sign of a binder} is its polarity for $\mu$ and the opposite polarity for $\nu$.

For each component containing binders, take the largest number of constant-sign runs in the list of binders on a downward syntax path within the component. A nonempty one-sign list has one run. The rank is the maximum over components, with default zero. A component is \emph{strict} if, for every binder in it, all occurrences of its own variable are reached from its body without traversing an implication domain.

The systems $\Hi d$ and $\Hm d$ restrict, respectively, $\Pmu$ and $\Pm$ to rank at most $d$. In $\Rm d$ the rank bound is applied only to components that are not strict. All invariants in the specified language are permitted.
\end{dfn}

A change of the sign outside a component reverses all its signs and leaves the count unchanged. A component has a highest node, and a nontrivial return to a higher node is possible only by a bound-variable edge. In particular every nontrivial recursive component starts at a binder. Substitution of an independent predicate expression, closed in the active letters, creates no return from that expression into its context. Substitution for a recursive letter can delete return edges. It cannot merge the inserted closed copies with the surrounding component. In the case of $\Rm d$, a piece of a strict component remains strict. These observations ensure closure of the displayed schemes under the substitutions used in them.

For example, $\mu X.\mu Y.(P\lor(X\land Y))$ has just one run. Replacing the inner expression by $\nu Y.(P\lor(X\land Y))$ gives two runs but the component is strict. The operator \eqref{p:crossdef} has two runs in the example of Section~\ref{p:cross}, since the inner least point lies in an implication domain and calls the outer letter from another domain. Finitely iterated definitions with no open reference to an enclosing binder have rank at most one regardless of the number of completed definitions they use.

\begin{prop}[Expansion]\label{p:expand}
There is an interpretation of $\Bi d$ in $\Hi d$ fixing arithmetic, and of $\Bc d$ in the classical version of $\Hi d$. Every expanded recursive component has at most $d$ binders on a downward path, even if like signs are counted separately.
\end{prop}
\begin{proof}
For fixed coefficients define expressions from the last row upwards, keeping earlier letters open.
\[
 M_i(X_0,\ldots,X_{i-1})=
  \mu X_i.\ F_i[D](X_0,\ldots,X_i,M_{i+1}(X_0,\ldots,X_i)).
\]
Omit the last argument at $i=m-1$. This notation supplies precisely the inputs used by the row. By \eqref{p:step}, $M_{i+1}$ is the only deeper solution needed. Inductively the occurrences of $X_j$ in $M_i$ have sign $(-1)^{i-j}$ for $j<i$. In the step the occurrence of $M_{i+1}$ is negative, so the two signs multiply correctly, including for $X_i$ itself. Thus every binding is positive. Along any branch of this expansion there is at most one new binder per row. The older coefficients are independent of these letters.

For a fixed substitution $X_0=A$, the specialized rows on the tail are equivalent to the rows with retagged coefficients $D\mid A$ by their coding equations. Induction on the length of the tail, using extensionality, identifies $M_1(A)$ with the first tail solution. Hence the closure and leastness for $M_0$ interpret exactly the two axioms in Definition~\ref{p:B}. We expand the original signed rows before doing any retagging. Inserting a tagged union containing a still open letter indiscriminately at both polarities of an oracle would invalidate the syntactic polarity check.
\end{proof}

\subsection{A local calculation for syntax graphs}

Here and in the following lemma, a \emph{translation of an operator} means an expression with the open input interpreted by an arbitrary target formula. For every fixed finite list of expressions the assertions about it are derivations in the target theory. In particular a proof that a translated binder is least is required for every definable test predicate of the target.

\begin{lem}[Evaluation by levels]\label{p:compile}
The following are interpretations preserving the arithmetic language.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item $\Hi d$ in $\Bi{d+1}$, and $\Smu$ in $\Bi1$.
 \item The classical system for $\Hm d$ in $\Bc d$.
\end{enumerate}
For fixed external coefficients the interpretations commute with their substitution up to provable equivalence. In the standard Boolean model the classical interpretation computes the ordinary fixed point extensions.
\end{lem}
\begin{proof}
We first describe the construction for $\mu$ alone. Work from terminal components of the syntax graph back towards the root. A subexpression already solved, including one at a number assignment supplied by the current state, can be used as a coefficient. Work in a component with highest binder $b$. Orient the signs of its nodes by declaring $b$ positive. For a predicate occurrence the resulting sign coincides with that of its binder by positivity. Assign the top binder level zero. On descending to the next binder in this component keep the level for an unchanged sign and increase it by one for the opposite sign. Each binder thus has a level $i<d$ with the prescribed parity.

\topic{Number states}
Each binder has a state for every assignment to its captured number parameters and every current argument. Its defining row points to the body evaluated with that argument. A syntactic application of the binder enters this state at the value of the supplied term. A recursive occurrence does the same with the captured parameters of the binder it calls. Concretely, rename bound number variables apart, store the assignments on the binder spine as a finite tuple, and at a return discard the inner coordinates and overwrite the argument of the called binder. These operations are primitive recursive. Thus an update inside a quantifier cannot change a captured parameter at a recursive call. An independent component with open number parameters represents a disjoint family of instances. Lemma~\ref{p:tri} justifies specializing an instance by its tuple of parameters.

\topic{Intuitionistic rows}
For an ordinary subformula in the region of its nearest enclosing binder of level $i$, assign level $i$ if its sign agrees with that binder, and $i+1$ otherwise. Use a gate at that level for each such syntax position. Connectives other than implication use the same sign on their children. Implication points to the opposite sign for its antecedent and to the same sign for its consequent. A subformula in a completed component can instead be used directly as a terminal. Descending to the next binder needs at most level $i+1$, and a variable call returns to a level at most $i$. Thus all the rows in Section~\ref{p:blocks} are legal, including \eqref{p:step}. A gate at level $d$ may be needed inside the last binder. For strict $\mu$ formulas every node on a return path has the sign of the highest binder. An implication domain meeting the component would place some returning occurrence in a forbidden domain. One level therefore suffices for $\Smu$.

\topic{Classical rows}
First replace $\nu X.L$ by $\neg\mu Y.\neg L(\neg Y)$, with the appropriate number argument. Complementation exchanges the two extremality tests classically, and exactly reverses the sign at this binder while preserving the signs below it. This realizes the sign convention of Definition~\ref{p:rank}. It does not change the count.

Within the region of a binder of level $i$ put all its logical gates at level $i$. Push negations through just this finite logical region, stopping at binder applications, recursive calls and coefficients. Conjunction and disjunction exchange under negation, as do the quantifiers, and $A\to B$ becomes $\neg A\lor B$. A terminal is now read positively or complemented. At a live call, an unnegated target has the same parity as $i$. A negated target has opposite parity and is read by the single test $X_j(u)\to\bot$. The target level is still at most $i+1$. The logical region needs no additional level. This construction uses classical logic in an essential way.

\topic{Verification of leastness}
For precision, consider the solved graph rather than just its equations. Acyclic logical gates with prescribed boundary values evaluate to their specified operations, by induction on their remaining syntax. The following elimination verifies the recursive case. Restrict to a component as in Lemma~\ref{p:tri} and discard empty initial levels. Split the states for its highest binder from the rest of the first level, and call their tentative predicate $A$. By Lemma~\ref{p:split} the projection onto these states is the least solution of the row obtained by solving the remaining graph with all calls to this binder replaced by $A$. That remaining graph is available in the very same language by using a coefficient for the masked states.

After this replacement the old return edges into the highest binder have gone. Decompose the remaining graph into its syntax components. Restrictions and substitution of the solved lower parts are justified by Lemma~\ref{p:tri}. In each new recursive component the highest remaining binder still has minimum level, since levels never decrease from one binder to the next on a descending path. Gates belonging to a region above it cannot belong to that component without a return to a binder above it. In the classical construction the signed terminal gates for a call are read in the region of the calling binder. This observation applies to them as well. Induct on the number of remaining binders. Each new component computes the appropriate nested solution with $A$ held fixed, with all extremality instances. What remains of the top body consists of acyclic logical operations on those solutions and $A$. The effective first row on $A$ is therefore precisely the translated body. Lemma~\ref{p:split} proves the required leastness against any target candidate. If the highest binder is vacuous this reduces to the constant row. The argument works simultaneously at all numerical arguments, or on one captured environment by the disjoint-family assertion. No assumption of uniqueness for a recursive equation has been used.

Finally, two translations of the same expression with equivalent inputs give equivalent outputs. Induct on syntax, using at a binder the two extremality rules just proved, each tested at the other output. The same induction with an independent expression substituted for an open input proves the substitution assertion, even if recomputing components after substitution changes their partition. This verifies all axiom instances. The Boolean standard-model argument is identical with arbitrary subsets in place of definable predicates.
\end{proof}

\begin{cor}\label{p:interleave}
For every $d\geq1$ there are arithmetic-preserving interpretations
\[
  \Bi d\ \longrightarrow\ \Hi d\ \longrightarrow\ \Bi{d+1},
   \qquad
  \Bi1\ \longleftrightarrow\ \Smu .
\]
In particular $\Hi{d+2}$ proves reflection for a theory interpreting $\Hi d$ in the sense of Theorem~\ref{p:reflB}.
\end{cor}

There is a useful sufficient condition for dropping the extra intuitionistic level. If a level-$d-1$ binder has no gate of opposite sign in its own region on a return path, the intuitionistic construction uses just $d$ levels. This includes the case where the bottom regions are strict in all the still active letters.

\section{Arithmetical calibration}\label{p:calibrate}

\subsection{Returning from classical reasoning}

We need a version of the negative and Friedman translations in which the syntactic rank is explicit. The argument is a relative form of the method in \cite[Appendix C]{CD}. It is useful to have a single nucleus and to use provable equivalence in the substitution step.

\begin{lem}[Relative translation]\label{p:negative}
For a fixed arithmetical formula $Q$ write $jB=(B\to Q)\to Q$. Every classical derivation in the least fixed point language translates intuitionistically, without increasing the rank or the maximum binder count inside a recursive component. For an arithmetical $\Pi^0_2$ conclusion the original sentence is derivable intuitionistically.
\end{lem}
\begin{proof}
Protect parameters of $Q$ by renaming. Translate $\bot$ as $Q$, every other atom $A$ as $jA$ (including $X(t)$), and keep $\land,\to,\forall$. For $\lor,\exists$ apply $j$ to the corresponding operation on translated constituents. Finally put
\[
  ((\mu Xx.L)(t))^q=j\big((\mu Xx.L^q)(t)\big).
\]
Every translation $B^q$ follows from $Q$ and is $j$-stable. For implication only stability of its consequent is needed. For a universal, a test of one instance gives a test of the universal. For $j$ itself use idempotence. Formula substitution satisfies
\[
 (L(B))^q\ \leftrightarrow\ L^q[B^q/X]
\]
by induction using $jB^q\leftrightarrow B^q$ at an atom and extensionality at a binder. More generally $L^q[D/X]$ and $L^q[jD/X]$ agree for any $D$, since each atom $X(t)$ was wrapped in $j$.

The proof translation is the standard stable interpretation of classical logic. From $jA$ and $A\to B^q$ obtain $B^q$ by stability, which gives the eliminations for the wrapped disjunction and existential. For excluded middle a refutation into $Q$ of both alternatives itself proves the negative alternative. Equality replacement uses stability of the translated conclusion. The defining number equations imply their wrapped versions, the negative successor axiom uses elimination into $Q$, and injectivity uses elimination into the stable equality translation. Number induction applies directly to the translated predicate.

At a binder put $M=\mu X.L^q$. Closure of $M$ gives $L^q[jM/X]\inc jM$ by the last substitution observation. For the translated induction premise $L^q[B^q/X]\inc B^q$, leastness gives $M\inc B^q$ and stability gives $jM\inc B^q$. All new paths to active letters have only pairs of additional domain crossings. No new binder is introduced.

To recover $\forall x\exists y\,D(x,y)$ take a fresh parameter $a$ after instantiating the classical proof at $a$ and set $Q=\exists y\,D(a,y)$. For the atomic test, $D(a,y)\to Q$ yields $jD(a,y)\to Q$. Hence $j\exists y\,jD(a,y)$ entails $Q$. Generalize in $a$. Primitive recursive tests may be read as atoms in the corresponding finite definitional extension.
\end{proof}

\subsection{Removing entire strict components}

\begin{lem}\label{p:hybrid}
For $d\geq1$ the realization predicate for a formula of $\Rm d$ can be given in $\Hm d$. Its correctness, including the transport and both extremality arguments of Section~\ref{p:real}, is provable there. In particular every $\Pi^0_2$ theorem of $\Rm d$ is a theorem of $\Hm d$.
\end{lem}
\begin{proof}
Use \eqref{p:thunk} and process the strongly connected components from their independent subexpressions towards the root. When a component is strict apply Lemma~\ref{p:factor}, treating already completed independent realizability relations as coefficients. To justify this local use, a gate in the component lying in an implication domain along a return to a currently open binder would give a non-strict occurrence for the binder reached by that return. Equivalently, if an antecedent below an open binder uses that binder, the occurrence itself witnesses non-strictness. Thus the local factoring induction with the active letters designated has exactly the required independence. Each accessibility relation it introduces is already formed and adds at most a fresh rank-one component. The construction also works with fixed interpretations for open letters treated as coefficients.

In every remaining component retain the original binders, changing to pairs of arguments and using the realization clauses. The new tests and program runs introduce no extra binders. Each original implication reverses variance just on its input. Tags and graph tests do not change the polarity of any live occurrence. Thus the rank of the retained part does not increase. In particular a $\mu$ or $\nu$ left in the translation can be tested at any $\Hm d$ predicate. When checking one extremality instance an opened letter may break a component into several pieces. Keeping the original decomposition with that letter fixed, or refactoring the smaller pieces, yields equivalent solutions by the two extremality tests on the same body. This proves substitution by induction on the opened expression. It allows exactly the auxiliary relations used in Lemma~\ref{p:map} and Theorem~\ref{p:realization}. Applying the latter proof and reading a numerical witness gives the assertion.
\end{proof}

\begin{thm}\label{p:cal}
For every $d\geq1$,
\[
 \Hi d\twosame\Hm d\twosame\Rm d\twosame\Bc d.
\]
Moreover $\Hi{d+1}$ proves $\Con(\Bc d)$ using at most $d+1$ nested binders in any one component. Under consistency of $\Bc d$, $\Rm d$ cannot prove this sentence.
\end{thm}
\begin{proof}
Start with $\Rm d$. Lemma~\ref{p:hybrid} takes universal-existential theorems to $\Hm d$. Classical logic and Lemma~\ref{p:compile}(ii) take these to $\Bc d$. Proposition~\ref{p:expand} and Lemma~\ref{p:negative} bring them back to $\Hi d$, which is included in both larger systems. For consistency use classical reflection in Theorem~\ref{p:reflB} followed by expansion and the same translation at $d+1$. The numerical bound on binders follows from Proposition~\ref{p:expand}. A proof in $\Rm d$ would give one in $\Bc d$, contrary to second incompleteness.
\end{proof}

The proof separates two kinds of reasoning. In the block language we have genuine intuitionistic truth for the preceding intuitionistic language. For $\Hi{d+1}$ against $\Rm d$ we have used classical truth and a translation of its arithmetical consequence. The latter need not supply intuitionistic disquotation for arbitrary formulas of $\Rm d$.

\subsection{The endpoints}\label{p:ends}

Set $\Ta=\CA1$ and $\Tb=\CA2$. The remaining identification is with the first signed level.

\begin{lem}\label{p:t1}
$\Bc1$ and $\Ta$ agree on arithmetical sentences. Every $\Pi^0_2$ theorem of $\Ta$ is provable in $\Smu$.
\end{lem}
\begin{proof}
A one-level block is a positive arithmetical definition over earlier completed relations. Finite proofs therefore translate to $\ID_{<\omega}$. Conversely each finitely iterated positive arithmetical definition can be read in the classical rank-one language, since the earlier predicates are closed. Lemma~\ref{p:compile}(ii) applies. Number parameters become coordinates which do not change during a return, and finite simultaneous definitions at one stage use tagged states. For an individual induction test keep the other independent slices unrestricted. The first assertion now follows from the usual arithmetical conservativity over $\ID_{<\omega}$, as stated in \cite[Theorem 6.1]{DM}.

The second assertion was proved independently in Lemma~\ref{p:treelemma}.
\end{proof}
Theorem~\ref{p:cal} at $d=1$, the lemma and Theorem~\ref{p:joint} give the endpoint claims in Theorem~\ref{p:mainC}.
\subsection{Conservation for the whole accessibility language}\label{p:conserv}

The previous comparisons with classical theories were restricted to numerical sentences of a particular form. Between the intuitionistic theories one can recover much more. In this subsection identify the language of $\D$ with its literal expansion by accessibility binders.

\begin{thm}[Full conservation over accessibility]\label{p:good}
Let $A$ be any formula of $\D$, allowing number parameters and an additional predicate $U$. In the finite calculi,
\begin{align*}
 \Sm[U]\vdash A&\quad\Longleftrightarrow\quad
 \Smu[U]\vdash A\quad\Longleftrightarrow\quad\D[U]\vdash A,\\
 \Rm d[U]\vdash A&\quad\Longleftrightarrow\quad\Hm d[U]\vdash A
                       \qquad(d\ge1).
\end{align*}
In particular the first line and the second line each hold for \emph{all} first-order arithmetical formulas. The construction is effective given a finite proof.
\end{thm}

We adapt the idea of partial oracles in Goodman realizability \cite{Fri,BS}. Here the oracle is used only to supply disjuncts and numerical witnesses for finitely many fixed formula patterns of the end formula. A demand for convergence and a demand for correctness of a returned value will be separate. This separation is what keeps the live letters out of the convergence test.

\begin{proof}
Fix $A$ as in the theorem. Let a condition $p$ be a finite partial function with the following keys and constraints. A key specifies an occurrence of a disjunction or existential quantifier among the subformulas of $A$ and the tuple of values of its free number variables. Include subformulas of the edge formulas of all accessibility definitions, with both endpoint arguments free where necessary. A disjunction answer must be a bit whose selected disjunct holds. An existential answer must be an actual witness for its body. The assertions about answers are the original formulas in $\D[U]$. There are finitely many patterns, so the resulting predicate on finite lists is a single formula of the target language. In particular no coded satisfaction predicate is assumed. The empty list is a condition. Write $q\succeq p$ when $q$ is a condition extending $p$. At a key whose formula holds, any condition can be extended to one giving an answer. One uses the existing entry if present and otherwise the given disjunction or existence proof. Only the finite domain test is decided.

\topic{Computations}
Let $e^q(u)\simeq v$ in this proof mean that a finite computation with oracle $q$ returns $v$, where an unanswered query cannot yield a result. The finite computation relation is arithmetical, deterministic and preserved by extension. For a result predicate $D(r,v)$ put
\[
\begin{split}
 \Run_p(e,u,D)\ \Longleftrightarrow\
 &\forall q\succeq p\,\exists r\succeq q\,\exists v\, (e^r(u)\simeq v)\\
 {}\land{}&\forall r\succeq p\,\forall v\, (e^r(u)\simeq v\to D(r,v)).
\end{split}
\]
This assertion persists. Programs are composed by actually running the first computation before the second. If $\Run_p(e,u,D)$ holds and, whenever $D(r,v)$ at $r\succeq p$, the next computation at $v$ satisfies $\Run_r$ for the final predicate, then the composite satisfies $\Run_p$ for it. To get convergence extend twice, preserving the first result. For correctness of \emph{any} terminating run use its two subcomputations at the same final condition. All specializations, delays and index recursions of Section~\ref{p:real} work with this computation relation because they copy the oracle queries to the same oracle and the index-forming operations use no query.

\topic{Evidence at a condition}
Write $p,e\V B$ for the modified relation. Use the same clauses for atoms, pairs, tags and witnesses as before, at $p$. Read an open letter by a relation on triples $(p,a,e)$. Replace the universal and implication clauses by
\[
 \begin{aligned}
 p,e\V\forall x\,B(x)&\ \Longleftrightarrow\
     \forall a\,\Run_p(e,a,\lambda r,v.\ r,v\V B(a)),\\
 p,e\V(B\to C)&\ \Longleftrightarrow\
     \forall q\succeq p\,\forall u\,
         (q,u\V B\to\Run_q(e,u,\lambda r,v.\ r,v\V C)).
 \end{aligned}
\]
The operator for a binder at $(p,a,e)$ is
\[
        \mathrm{Cond}(p)\land
             \Run_p(e,0,\lambda r,v.\ r,v\V_{X:=Z} L(X,a)).
\]
At either extremum membership persists by the equation, since the displayed body persists even for a raw trial $Z$. Ordinary formula induction then gives persistence for formulas on any cone where the open assignments persist. Substitution uses extensionality at arbitrary trials as before.

The first line of $\Run_p$ is independent of every output predicate. In the second line a demand $E(r,v,t)$ on an open relation becomes the demand
\[
          \exists r\succeq p\,\exists v\,
                  (e^r(u)\simeq v\land E(r,v,t)).
\]
For implication include the existential choice of $q\succeq p$ and the input satisfying its antecedent at $q$, with $r\succeq q$. At a strict occurrence all the antecedent tests are independent of the designated letters. Thus the proof of Lemma~\ref{p:factor} applies with condition, argument and program as the state. In particular a strict binder is again $C\land[R]Z$ with $R$ already defined. Lemma~\ref{p:box} gives both extrema for arbitrary tests in the target. For $\Rm d$ use the same factoring on strict components, retaining other binders by Lemma~\ref{p:hybrid}. The condition predicates are fixed independent coefficients. All non-strict paths in the retained part still have the original polarities and rank.

\topic{Soundness on a cone}
For a proof from assumptions there is a program on the number assignment and the assumption codes which, whenever those codes realize the assumptions at $p$, satisfies $\Run_p$ with output evidence for the conclusion. Here $p$ is arbitrary and is not supplied as input to the program. The program can only query its finite oracle. For implication introduction delay the subderivation until the argument is supplied. The old assumptions persist to the new condition. Universal introduction is the same operation on a number argument. For elimination run the premise computations and then the application, using the composition rule. Pairing runs both computations, case selection runs the selected branch, and existential elimination takes the witness and evidence from the returned pair. At number induction compose the step computations by ordinary induction, retaining the current condition in the assertion being proved. Arithmetic and equality act as in Theorem~\ref{p:realization}.

We detail the fixed point steps to address locality. For a fixed starting condition $p$ a map of evidence acts at every $r\succeq p$ and returns results in the sense of $\Run_r$. Transport as in Lemma~\ref{p:map} uses composition for the logical cases, in particular the input map, original arrow and output map in that order. At a binder use the delayed index \eqref{p:recmap}. For the least case use the global test
\[
                Q(r,a,e)=(r\succeq p\to W(r,a,h(a,e))),
\]
where $W$ is the new least relation. On the cone the map $h$ takes this test to $W$ by construction, so applying the body map after forcing the old code proves closure of the test there. Outside the cone the implication requires nothing since to prove the test one assumes $r\succeq p$. For the greatest case use
\[
       Q(r,a,b)=(r\succeq p)\land\exists e\,(V(r,a,e)\land b=h(a,e))
\]
with $V$ the old greatest relation. Unfolding $V$ and composing the body map makes this a post-fixed test, since computations only extend $r$. In both cases the displayed $h$ produces a delay index immediately. The use of a map on the smaller body only requires the trial assignments to persist on the cone, as these two tests do.

Closure of a least predicate delays evidence, and unfolding a greatest predicate forces it. For the leastness rule, let $h$ be the recursive computation of Theorem~\ref{p:realization}, executing the force, body map and premise computation in sequence, and let $B$ be the invariant. Use
\[
 Q(r,a,e)=\bigl(r\succeq p\to
     \Run_r(h,\seq{a,e},\lambda t,v.\ t,v\V B(a))\bigr).
\]
On the cone this gives the map from $Q$ to the realizing relation of $B$. Therefore the three computations composed on the lifted body at $Q$ establish the displayed assertion, proving closure globally. For the greatestness rule use the delayed index $h$ of that theorem and the test
\[
   Q(r,a,e)=(r\succeq p)\land
         \exists b\,\bigl((r,b\V B(a))\land e=h(a,b)\bigr).
\]
Execute the premise computation on $b$ and transport its result into the body at $Q$. This proves post-fixity. These arguments justify the soundness induction without assuming a generic total oracle or distributing a double negation across a universal quantifier.

\topic{Reading back the chosen formula}
For every subformula pattern $B$ of $A$, including the chosen accessibility edges, we prove the following two assertions simultaneously.
\begin{enumerate}[label=\textup{(\alph*)}]
 \item At any condition, $p,e\V B$ implies the actual formula $B$.
 \item There is a program $c_B$ on the number assignment such that $B$ implies $\Run_p$ for $c_B$ with result evidence for $B$, at every condition $p$.
\end{enumerate}
At an atom use its truth and the constant code zero. Conjunction projects or composes. At a disjunction or existential, reading evidence gives the answer directly. In the other direction the constructor queries the specified key and then constructs evidence for the answer. The extension property proves dense convergence, and every returned answer meets the condition test. A universal is constructed by returning the index for its instances and read by running the supplied code on an arbitrary number at some extension. To read an implication, assume its actual antecedent, obtain a realizing input at an extension by (b), then an output at a further extension and use (a) for the consequent. Conversely return an index which, on an input realizing the antecedent, executes the constructor for the consequent. Its correctness follows from (a) for the input and the actual implication.

For $\Acc_R(a)$ the edge $R$ already satisfies both assertions. Use the global pre-fixed test $Q(p,a,e)=\Acc_R(a)$. At a member of the lifted body at $Q$, force the code at some extension. For each actual edge $R(a,b)$ take the universal instance at a further extension, construct an edge realizer by (b), and apply the obtained implication there. Its result gives $\Acc_R(b)$ by the test. This proves $\Acc_R(a)$ by closure, and proves (a) by leastness. Conversely the constant returning index $k$ of Proposition~\ref{p:small}, with $((k\ap0)\ap b)\ap r=k$, realizes accessibility at every condition whenever it holds. Induct on accessibility, using (a) at an edge to apply the hypothesis for $b$ at every extension. Every application of $k$ here is a total index-forming computation. The constructor returns $k$, giving (b). This completes the structural induction.

Apply soundness at the empty condition. The first line of $\Run$ gives a condition and a code where the second line supplies evidence of $A$. Assertion (a) yields $A$ in the target. Free number variables can be closed universally. The converse implications follow by inclusion, proving the theorem.
\end{proof}

This use of finite partial functions is specific to the fixed end formula. The separation in Theorem~\ref{p:mainA} persists even though the entire strict mixed theory is conservative over the accessibility theory in its own language.

\begin{cor}[Reflection for the strict theory itself]\label{p:consm}
For every fixed formula $A(x)$ of $\D[U]$, write $A^\flat$ for its expansion in $\Sm[U]$. Then
\[
  \Pmu[U]\vdash
  \forall n\,\bigl(\Pr_{\Sm[U]}(\code{A^\flat(\dot n)})\to A(n)\bigr).
\]
In particular $\Pmu\vdash\Con(\Sm)$. The extra positive definition for this last result can still be taken to be the single truth predicate of Section~\ref{p:cross}. If $\Sm$ is consistent, this is a universal arithmetical sentence separating $\Pmu$ from $\Sm$.
\end{cor}
\begin{proof}
We record the syntactic uniformity needed for this inference. With $A$ fixed, the construction above gives a primitive recursive proof transformation $g_A$ whose verification is in $\HA$.
\begin{equation}\label{p:syntgood}
  \Prf_{\Sm[U]}(p,\code{A^\flat(\dot n)})
       \ \longrightarrow\
  \Prf_{\D[U]}(g_A(p,n),\code{A(\dot n)}).
\end{equation}
Use the condition formula for the patterns of $A$ with its argument slot left free. An instance at a numeral uses the assignment with that numeral in its slot. Thus the proof of reading back, including every induction on an actual accessibility predicate, is one fixed $\D[U]$ derivation specialized at the final numeral. To explain the rest of the verification, the following records can be generated with their proof codes.
\begin{enumerate}
\item For each subformula of the source proof record the formula for evidence with its environment, its persistence proof and the expressions for the base and each demand in the strict part. In this calculation letters serving as inputs are placeholders for predicate formulas. At a binder build the path predicate for the last demand and insert the proofs in Lemma~\ref{p:box}. Equivalence under specialization is generated by the same structural recursion, comparing the body at a common test and using the two extremality instances at a binder.
\item Record the indices for transport and their cone proofs on these expressions. Each logical case joins smaller derivations with the fixed proof of composition of computations. Each binder uses a proof template for the delayed index and one of the two test formulas above. These templates take the smaller map derivation with its predicate placeholders instantiated. They require no computation of the function whose index is being constructed. The specialization and self-reference identities are instances of the fixed finite-computation proofs in Section~\ref{p:real}, with the oracle argument retained.
\item Traverse the proof in premise order. Record the environment program and the derivation of the $\Run_p$ assertion with the assumption codes free. At a logical inference specialize the premise proofs and append the corresponding rule verification. At an induction or coinduction instance insert the preceding operator records, with the supplied invariant substituted. At the final vertex append the empty-condition and reading-back proofs.
\end{enumerate}
These are recursions on finite input trees and lists of previously computed strings. Predicate placeholders in proof templates are eliminated by syntactic substitution, renaming bound variables first. In the first two traversals induction on syntax checks that each record has the indicated end formula and is a derivation with the designated placeholders. At the third traversal induction on the processed proof length checks that each referenced premise record has the required assignment list and conclusion. Concretely, the checks for joining two proofs are equality of the intervening formula codes after substitution and freshness of the new variables. The latter is obtained by taking indices above the largest used index. At a binder, strictness makes the computed demand relation independent of the live trial, so the inserted accessibility axiom passes the target axiom test. These are arithmetic inductions on codes proving \eqref{p:syntgood}. They assert no semantic soundness for arbitrary coded formulas inside $\HA$. The same verification works for proofs without $U$.

Apply Theorem~\ref{p:reflectD} to the output of \eqref{p:syntgood}, interpreting the predicate by $U$. Disquotation for the fixed pattern with a numerical argument, and calculation of the substituted numeral by number induction, give the formula in the corollary. Take the constantly false sentence and omit the extra parameter for the consistency assertion. The proof uses the one non-strict truth definition only for the target reflection step. The nonderivability is the second incompleteness theorem for $\Sm$.
\end{proof}

\section{Predicates that cannot be eliminated}\label{p:diag}

A failure of arithmetical conservativity by itself says little about the possibility of defining the same predicate by another formula. We separate two kinds of definability using a common observation. Work in the standard numbers. Let $\Vert A\Vert$ be the set of its number realizers from Section~\ref{p:real}. For a relation $Z$ on pairs put
$\Supp Z=\{a:\exists e\,Z(a,e)\}$.

\begin{lem}[Reading a classical predicate]\label{p:read}
For the translation of Lemma~\ref{p:negative} with $Q=\bot$, and any assignment of realizing relations $\rho_X$ to open letters, a least fixed point formula $A$ satisfies
\[
 \Vert A^q\Vert_\rho\ne\varnothing
 \quad\Longleftrightarrow\quad
 \NN\models A\,[\Supp\rho_X/X].
\]
For each fixed $A$ there is a uniform realizer on all the true instances of the translation. No effectiveness of the assigned relations is required.
\end{lem}
\begin{proof}
A double negation has all indices if its operand has a realizer, and none otherwise. This handles atoms and the wrapped disjunction and existential, using existence of a single witness in the metatheory. For conjunction pair the uniform realizers, and for a universal use the program returning the uniform realizer of the body. For implication return the uniform realizer of the consequent regardless of the input. If the antecedent is false there is no required input. In the converse direction any realizer maps evidence of a true antecedent to evidence of the consequent.

For the binder let $\Phi$ be the operator in \eqref{p:thunk} for $L^q$, and $F$ the classical operator for $L$. By the body induction for \emph{arbitrary} $Z$,
\[
                 \Supp(\Phi Z)=F(\Supp Z).
\]
Here evidence can be delayed and any successful delay can be forced. Consequently $\Supp(\mu\Phi)$ is fixed by $F$. For every pre-fixed $B$ of $F$, $B\times\NN$ is pre-fixed for $\Phi$, giving the other inclusion. Applying the outside double negation now provides a uniform realizer. The induction never assumes a uniform choice of witnesses for an unwrapped existential.
\end{proof}

\begin{prop}[Exact support classes]\label{p:support}
For each $d\geq1$ the following classes of subsets of $\NN$ coincide, with no free predicate parameters.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item the sets defined in the standard model by $\Bc d$ formulas,
 \item the supports $\{a:\Vert A(a)\Vert\ne\varnothing\}$ for $A$ in $\Hi d$,
 \item the same supports for $A$ in $\Rm d$.
\end{enumerate}
All the reductions on formula codes are effective.
\end{prop}
\begin{proof}
Expand a $\Bc d$ formula by Proposition~\ref{p:expand} and use Lemma~\ref{p:read}. The second class is contained in the third. For the last inclusion take $\exists e\,(e\V A(a))$ as constructed by Lemma~\ref{p:hybrid} and use the classical interpretation in Lemma~\ref{p:compile}. The standard powerset solutions agree with all the constructions by their extremality proofs. Each operation is a finite syntactic construction for fixed $d$.
\end{proof}

\begin{thm}[A diagonal at every level]\label{p:diagH}
There is a unary formula $D_d$ of $\Hi{d+1}$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
 \item its standard extension differs from that of every $\Hm d$ formula,
 \item no $\Rm d$ formula is provably equivalent to it in $\Pm$.
\end{enumerate}
Here unary formulas have no other free parameters.
\end{thm}
\begin{proof}
Use a list $A_n(x)$ of all unary formulas of the block language at level $d$, defaulting to $\bot$. Let $D(x)$ be the classical $\Bc{d+1}$ formula saying that $\Tr^d_\bot(A_x,\eta_x)$ fails, where $\eta_x$ assigns $x$ to the designated variable. By Theorem~\ref{p:reflB}, $D$ defines a set not in the first class of Proposition~\ref{p:support}. Expand $D$ into the classical least fixed point syntax and apply the translation of Lemma~\ref{p:read}. This gives $D_d$. In the standard Boolean model the negative translation preserves truth, and the support of $D_d$ is also the extension of $D$. Now apply Lemma~\ref{p:compile}(ii) for (i) and Proposition~\ref{p:support} for (ii). In (ii) a proved equivalence would have a realizer by Theorem~\ref{p:realization}, hence would preserve nonemptiness at every argument.
\end{proof}

The exemption for strict components in (ii) is significant. A strictly positive expression with both $\mu$ and $\nu$ may have arbitrary classical alternation. Removing implications by classical duality cannot by itself separate $\Sm$ from $\Pmu$ by provable equivalence.

\section{The ordinal of a signed level}\label{p:blockord}
We return to the free-predicate ordinal of Definition~\ref{p:orddef}. The comparison for $\Sm$ and $\Pmu$ was already obtained in Corollary~\ref{p:ordfirst}. For the signed theories we first get a chain of inequalities and then replace it by an exact level-by-level comparison.
\begin{cor}\label{p:ordcor}
The ordinal inequalities in Corollary~\ref{p:ordfirst} and Theorem~\ref{p:mainB} hold. More precisely
\begin{align*}
 \ord(\D)=\ord(\Smu)=\ord(\Sm)=\ord(\Bi1)
     &<\ord(\Bi2)\leq\ord(\Hi2),\\
 \ord(\Bi d)\leq\ord(\Hi d)
     &\leq\ord(\Bi{d+1})<\ord(\Bi{d+2})\leq\ord(\Hi{d+2}).
\end{align*}
\end{cor}
\begin{proof}
Use Lemma~\ref{p:prog} and the inclusions, followed by Corollary~\ref{p:interleave} with $U$ left open. Lemma~\ref{p:sum} applies to both versions of Theorem~\ref{p:reflB} and directly to Theorem~\ref{p:reflectD}.
\end{proof}

\subsection{Forcing a descending sequence}\label{p:descending}

One cannot read induction for an arbitrary predicate out of agreement on numerical theorems alone. The following interpretation of classical proofs preserves the rank of the recursive components. We give the construction since both the interpretation of falsity and the treatment of the predicate argument in a fixed point are important. For general background on syntactic forcing see \cite{Av}.

\begin{thm}[Transfer of transfinite induction]\label{p:transTI}
For any computably enumerable relation $E$ and $d\geq1$,
\[
   \Bc d[U]\vdash\TI_E(U)
       \quad\Longrightarrow\quad
   \Hi d\vdash\forall x\,\Acc_{E^{\rm op}}(x).
\]
Here $E^{\rm op}(x,y)=E(y,x)$. No linearity assumption is needed.
\end{thm}

\begin{proof}
Expand the classical block proof into classical positive $\mu$ syntax of rank at most $d$ by Proposition~\ref{p:expand}. In the intuitionistic target abbreviate $\Acc_{E^{\rm op}}(x)$ by $A(x)$. A condition $s$ is a nonempty finite $E$-descending sequence with an explicit computation witness for each edge. Extensions append entries and witnesses. We write $t\succeq s$ for extension, including equality, and
\[
                        b(s)=A(\operatorname{last}(s)).
\]
Being a condition and being an extension are primitive recursive. All quantification over extensions includes the condition test. The formula $b$ persists under extension, by unfolding accessibility at each successive entry. We use $b$ as the interpretation of falsity, without assuming its negation at any world.

\topic{Logic}
A family $D(s)$ is persistent if $D(s)$ implies $D(t)$ at every extension. For persistent families use the operations
\[
 (D\Rightarrow H)(s)=\forall t\succeq s\,(D(t)\to H(t)),
 \qquad \neg_b D=D\Rightarrow b,\qquad jD=\neg_b\neg_bD.
\]
Write $\mathop{\rm Box}D(s)=\forall t\succeq s\,D(t)$ even for a nonpersistent assignment. On persistent families $D$ implies $jD$, the operation $j$ is monotone and idempotent, and $b$ implies $jD$. For example, to obtain $\neg_b D$ from $\neg_b\neg_b\neg_b D$, at an extension with $D$ use $jD$ there. The reverse implication follows by introduction. This proves stability of negations and hence idempotence.

Translate arithmetic atoms by $j$ applied to the constant family of the atom. Use $b$ for falsity, pointwise conjunction and universal quantification, $\Rightarrow$ for implication and $j$ of the pointwise operation for disjunction and existential quantification. A predicate variable assigned an arbitrary relation $X(s,x)$ is read at $x$ as $j\mathop{\rm Box} X(-,x)$. A persistent stable family is unchanged by this convention.

The translated formulas persist, follow from $b$ and are stable under $j$. For conjunction and the universal quantifier project the double negation to each component. For an implication, assume its double negation at $s$ and its antecedent at $t\succeq s$. A relative negation of its consequent at any $u\succeq t$ now refutes the implication there by persistence of the antecedent. Thus the consequent holds at $t$ by stability. These verifications also give the logical rules. In particular a deduction from $D$ to a stable conclusion in a persistent context extends to $jD$ by monotonicity at all extensions satisfying that context. This gives elimination of the two wrapped operations. Excluded middle follows since a refutation of both alternatives supplies the negative alternative and refutes it. Equality substitution first uses actual equality, then this same stable elimination. The equations for arithmetic and successor axioms lift in the same way, using $b$ for an impossible equality. Number induction at any condition is ordinary induction on the translated formula there, using the step at that condition.

\topic{The binder}
Translate $\mu Xx.L$ by the ordinary least point on pairs $(s,x)$ of
\[
       D\longmapsto
       \bigl((s,x)\mapsto \mathrm{Cond}(s)\land
                     L^*(s,x, X:=D)\bigr).
\]
The superscript denotes the translation just given, so all reads of $D$ are through $j\mathop{\rm Box}$. At conditions, the resulting predicate $M$ is persistent and stable by the fixed point equation, since the body has these properties for \emph{every} raw assignment. This proves the binder case of the formula induction. Substituting $M$ for the letter in the source thus gives the translated body with parameter $M$. The same substitution statement holds for every translated test formula, by induction with extensionality at inner binders.

There is a locality issue for the induction axiom. Suppose at $s_0$ the translated pre-fixed premise holds for a translated predicate $K$. This gives closure only above $s_0$. Use the global induction predicate
\[
            D(t,x)=(t\succeq s_0\to K(t,x)).
\]
On the cone above $s_0$ it agrees with $K$. All translated operations are local on every such cone. For an inner least point, if two assignments agree on a cone, use as test for the first point the second point on the cone and truth outside, expressed by the same implication as for $D$. Closure follows by the locality induction for its body. Reverse the comparison to obtain equality. This proves locality by structural induction, independently of the verification of the translated axiom. It also justifies the use of this test when other letters are raw assignments. Now the body at $D$ implies $D$ globally, since whenever $t\succeq s_0$ the assumed closure applies there. Hence $M(t,x)$ implies $K(t,x)$ on the cone, proving the translated leastness conclusion. For the closure axiom use the fixed point equation. The domains of $\Rightarrow$ reverse signs exactly as in the original implication. The regularization $j\mathop{\rm Box}$ adds two reversals, and $b$ contains only a separate rank-one definition. No recursive component increases its rank.

\topic{The generic predicate}
Let $I(s,x)$ say that $x$ occurs in $s$. Interpret $U(x)$ by the stable family $\neg_b I(-,x)$. We claim that every condition forces progress for this predicate. Fix $x$ at an arbitrary extension $t$ satisfying the translated predecessor hypothesis. To force $U(x)$ it suffices to prove $b(s)$ at every $s\succeq t$ containing $x$.

If a displayed occurrence of $x$ is followed by $y$, then $s$ supplies an actual witness of $E(y,x)$. Such a witness implies the translated edge statement by the arithmetic clauses. The predecessor hypothesis therefore yields $U(y)$ at $s$, which together with $I(s,y)$ gives $b(s)$. If $x$ is last, take any $y$ with $E(y,x)$. Append $y$ and its witness to $s$. At this extension the same argument gives $A(y)$. Thus $\forall y\,(E(y,x)\to A(y))$, and closure gives $A(x)=b(s)$. This proves progress.

The translated proof of $\TI_E(U)$ now supplies $U(x)$ at the singleton condition $(x)$. Since $x$ occurs there, $A(x)$ follows. Generalization completes the proof.
\end{proof}

\begin{cor}[Equality at each rank]\label{p:equalTI}
For each $d\geq1$, the four theories $\Hi d,\Hm d,\Rm d,\Bc d$ certify the same indices in Definition~\ref{p:orddef}. Consequently
\begin{align*}
 \ord(\Hi d)=\ord(\Hm d)=\ord(\Rm d)=\ord(\Bc d)
    &<\ord(\Hi{d+1}),\\
 \ord(\Pmu)&=\ord(\Pm).
\end{align*}
\end{cor}
\begin{proof}
Take a proof with a free predicate in $\Rm d$. Realize it by Lemma~\ref{p:hybrid} and use the argument of Lemma~\ref{p:prog}, which only inspects the final order and progress formulas. This gives the same certificate in $\Hm d[U]$. Classical compilation gives it in $\Bc d[U]$. Conversely Theorem~\ref{p:transTI} gives accessibility in $\Hi d$. Testing accessibility at $U$ gives transfinite induction. The order axioms transfer separately by Theorem~\ref{p:cal}, since for computably enumerable $E$ they have a $\Pi^0_2$ presentation provably equivalent already in $\HA$. For example, transitivity quantifies over the two input witnesses and asks for an output witness. The inclusions finish the equality. The strict comparison is Theorem~\ref{p:mainB}. Every unrestricted proof has some finite rank, giving the last equality.
\end{proof}

The proof works with a forest of finite descents. It uses no choice of an infinite branch and no assumption that a nonaccessible node has a nonaccessible predecessor. It gives a uniform transformation for each proof of induction, rather than a numerical test for whether the given relation is well-founded.

\subsection{Presentations by primitive recursive relations}
The same suprema are obtained with primitive recursive orders on all numbers. For a certified $E_e$ call $\seq{n,b}$ good if $b$ is the least bound by which every distinct pair of numbers at most $n$ has received a comparison witness. This is primitive recursive, and finite induction using comparability supplies a unique good code for each $n$. Order the bad codes first in numerical order, then the good ones in $E_e$ order of their first coordinates. For two good codes the larger bound suffices to decide the comparison. Induct over the bad codes by number induction, and over the good ones by applying the given transfinite induction with
$\forall b\,(\mathrm{Good}(n,b)\to U(\seq{n,b}))$. This substitution is allowed because the original predicate letter was free throughout. The good part contains an isomorphic copy of the given order.

If linearity of a primitive recursive presentation is only assumed externally, let $G(n)$ check linearity on the finite interval through $n$. Order the good numbers by the original relation before the bad ones in numerical order. Internal linearity follows by the largest of the finitely many indices being compared. For good numbers use the original induction with $G(n)\to U(n)$, then apply number induction to the bad numbers. Externally all numbers are good. These comparisons concern the stated free-predicate measure. We do not extract notation systems for the intermediate ordinals.

\subsection{Proof lengths across adjacent levels}
\begin{cor}\label{p:speedcor}
The estimates apply to $(V,W)=(\Pmu,\Sm)$, to $(\Hi{d+1},\Rm d)$ and to $(\Bi{d+1},\Bi d)$ under the corresponding consistency assumptions. In particular no recursive upper bound on the weaker proof length as a function of the stronger one exists even for their common universal theorems of $\HA$.
\end{cor}
\begin{proof}
Take $B$ to be the proof-of-contradiction test for $\D,\Bc d,\Bi d$, respectively. Apply Theorem~\ref{p:reflectD}, Theorem~\ref{p:cal} and Corollary~\ref{p:cond}. Any recursive bound would give one on $\mathrm{BB}$ by taking a finite maximum over smaller arguments in \eqref{p:bbineq}. Such a bound would decide blank-input halting by bounded simulation.
\end{proof}

The theorem is about worst cases chosen from the common theorems, with length including the formulas. It does not assert a growth rate for the output of a total algorithm defined on every stronger proof. Such an elimination algorithm is already excluded by the separate universal sentence.

\section{One occurrence per binder and the cost of crossing a binder}\label{p:onecall}

The signed hierarchy also measures a purely syntactic restriction. A binder can be used non-strictly even if it is used only once. We ask how many of the binders have a non-strict return that passes through a \emph{different} binder. This separates the effects of multiplicity, polarity and nesting.

\begin{dfn}\label{p:crosscount}
In the $\mu$-only syntax mark a binder $b$ if some occurrence of its variable lies below another binder inside its body and the path from $b$ to that occurrence meets an implication domain. Both features must occur on the same path, in either order. Let the crossing count be the largest number of marked binders on a downward path within one recursive component. Use the following three subtheories of $\Pmu$, with the same full schemes and restrictions applied to all formulas.
\begin{itemize}
 \item $\mathsf J_s$ allows crossing count at most $s$.
 \item $\mathsf L_d$ allows at most $d$ binders per path within a component, and each binder may have at most \emph{one} occurrence of its own letter anywhere in its body.
 \item $\mathsf O_s$ allows at most $s$ non-strict variable occurrences in total in each recursive component. Each occurrence counts once, irrespective of how many domains it crosses.
\end{itemize}
Here an occurrence of a bound letter is counted at its reference, not at the binding symbol. These measures are taken on the defining syntax before unfolding, with different occurrences of identical subexpressions regarded as distinct. Numerals, number variables and calls to already completed predicates do not count as bound predicate references.
\end{dfn}

\begin{thm}[Occurrence bounds]\label{p:occ}
For every $d\geq1$,
\begin{gather*}
 \mathsf L_d\twosame\mathsf J_{d-1}\twosame\Hi d\twosame\Bc d,\\
 \ord(\mathsf L_d)=\ord(\mathsf J_{d-1})=\ord(\Hi d)=\ord(\Bc d).
\end{gather*}
For the unrestricted count of non-strict references this gives the bounds
\[
 \operatorname{Th}_{\Pi^0_2}(\Bc d)
   \ \subseteq\ \operatorname{Th}_{\Pi^0_2}(\mathsf O_d)
   \ \subseteq\ \operatorname{Th}_{\Pi^0_2}(\Bc{d+1}),
 \qquad
 \ord(\Bc d)\le\ord(\mathsf O_d)\le\ord(\Bc{d+1}).
\]
In particular $\Con(\Bc d)$ can be proved with crossing count $d$ and at most one reference to each bound letter. Crossing count $d-1$ does not suffice if $\Bc d$ is consistent.
\end{thm}

\subsection{Eliminating repeated calls}

\begin{lem}\label{p:lin}
There is an arithmetic-preserving classical interpretation of $\Bc d$ in the classical version of $\mathsf L_d$, also with a free parameter.
\end{lem}
\begin{proof}
Consider a signed $m$-level block of Section~\ref{p:blocks}. Work in classical logic. We will normalize its rows so that a row at $i$ has a single negative port to $i-1$ if present, a single negative port to $i+1$ if present, and no direct call to itself except at the last level, where one positive port is allowed. A port means a single occurrence of the specified predicate letter under quantification over its argument.

\topic{Rewriting references}
Read each original implication as a disjunction with the antecedent negated. Thus a reference to level $j$ has a positive literal for even $i-j$ and a negative one for odd $i-j$. Terminals are coefficients of either sign. Keep adjacent references. For $j<i-1$, put private forwarding states at $j+1,\ldots,i-1$, with the argument copied and with the intended destination recorded in a tag. Their first value is the negation of the state at $j$, and each successive value negates the preceding one. The original source asks for the negation of the state at $i-1$. There are exactly $i-j$ negations, giving the required literal. For a self-reference at $i<m-1$ make a private state at $i+1$ with row $\neg X_i(u)$ and read its negation at $i$. Use distinct tags or parameterized tags for these forwarding requests. No new reference calls a forwarding state except the specified direct reads along its route.

For fixed earlier inputs every forwarding state at the current level depends solely on an earlier level. It is a constant coordinate there. In the least solution it has that value by the equation. For the pre-fixed test in the other coordinates extend the test by exactly those constant values. The effective remaining row then uses the intended earlier inputs. This gives both leastness comparisons. In particular with level $i$ frozen the self-reference proxy in the next level supplies exactly the complement of the trial at $i$, and therefore restores the trial on being read back. These calculations are for arbitrary trials. Induction on the remaining levels proves the original effective first row on ordinary states, and closure and leastness on all such states. The proof uses classical double negation even for open trials.

\topic{Using each port once}
The new rows, including forwarding instructions, admit the single format
\begin{equation}\label{p:ports}
 \exists a\,\forall t\,\exists b\,\left(
 E(i,x,a,t,b)\ \land\
 \bigwedge_{j\in N_i}\forall u\,
       (G_j(i,x,a,t,b,u)\to \ell_j(u))\right).
\end{equation}
Here $N_i$ contains the existing neighbours and, only at the last level, $i$ itself. The literal is $\neg X_j(u)$ for a neighbour and $X_i(u)$ for the last self-port. The predicates $E,G_j$ contain no live letters. To obtain this form, the action is the original $a$. The test $t$ encodes the finitely many kinds of original clause and its numerical variables. For each test choose by $b$ a satisfied alternative of the clause, including a failed guard or a coefficient alternative. Validate the original enabling condition and the coefficient requirements in $E$. For a literal alternative the one corresponding $G_j$ selects its argument by equality. For other ports the guards are false. A malformed test imposes no demand. A constant or forwarding state uses a single compulsory alternative. The two directions are immediate by cases on the disjunct. The position of $\exists b$ after $\forall t$ avoids any choice principle. In particular adding a hundred tests using a port still leaves only one syntactic occurrence of its letter.

Now expand from the inside as in Proposition~\ref{p:expand}. At level $i<m-1$ the only occurrence of the next expression is at the one negative port. The only occurrence of $X_i$ is in that expression's port to the preceding level. It traverses exactly two port negations. The last binder has one positive self-port. For $m=1$ the self-port is the only one. Thus each binder has at most one occurrence, with at most $m$ on a dependent path. All coefficients are independent completed formulas.

For precision about interpretation of the theory, translate an individual constructor by this normalized expansion. Its successive tail equations with earlier trials fixed can be used by substituting the trials in the already normalized expression. The constant-coordinate calculation above identifies the restricted solution with the intended block also when its first argument is replaced by a translated invariant. Another normalization of the retagged tail agrees by the same calculation and mutual leastness, by induction on its length. Equivalences at lower coefficients are preserved by the same mutual tests. This verifies the coded closure and leastness instances without assuming that any unnormalized fixed point is available in the target. Auxiliary tests insert closed predicate formulas, so a bound letter of a test cannot become a recursive occurrence in the expression being tested.
\end{proof}

The relative translation of Lemma~\ref{p:negative} uses each translated input formula only once at an occurrence and adds only arithmetic copies of $Q$. Consequently it preserves the one-occurrence restriction. The forcing proof of Theorem~\ref{p:transTI} also uses each occurrence only once in $j\operatorname{Box} X$. The additional accessibility predicate has a single strict reference. In the locality argument a substituted candidate is a formula with all predicate binders closed, apart from the outside parameters. Thus both lower bounds in Theorem~\ref{p:occ} follow by using Lemma~\ref{p:lin} for the first classical expansion. We next give the upper bound.

\subsection{Counting genuine changes of sign}

\begin{lem}\label{p:peel}
The classical version of $\mathsf J_s$ has an interpretation in $\Bc{s+1}$ preserving arithmetic and a free predicate.
\end{lem}
\begin{proof}
Use the classical logical gates of Lemma~\ref{p:compile}, but assign binder levels by the following decomposition. Start at the highest binder $b$ of one recursive component, put it at level zero and orient its parity positively. Temporarily replace all returns to $b$ by an external input. Decompose the remaining component again into strongly connected components. For the highest binder $c$ of each resulting recursive component, keep the level of $b$ when its sign is unchanged and add one when it changes. Repeat inside each resulting component. Vacuous binders can be dropped. This differs from counting all the binders passed when descending the original syntax.

If $c$ has opposite sign then $b$ is marked. Indeed before freezing $b$, a path from $c$ back to $b$ exists. The first jump out of the syntax subtree of $c$ must land at $b$. A jump to a proper intermediate ancestor of $c$ would make that ancestor mutually reachable with $c$ even after deleting $b$, contradicting the choice of $c$. A jump above $b$ cannot be part of this path within the current component with its earlier boundaries frozen. Thus a variable of $b$ occurs below $c$. The path down to $c$ crosses an odd number of implication domains, since the binders are both least and the signs differ. The return is non-strict and passes through another binder. The successive highest binders in a chain of the decomposition lie on one original downward path. Hence each increment charges a different marked binder on that path. No level exceeds $s$.

One detail is needed for the row format. Components independent after freezing a letter can still have one-way calls between them, and a downward call can now skip levels. Route a positive classical reference skipping levels through private forwarding states at the intermediate levels. In the signed representation negate at each parity change, as in Lemma~\ref{p:lin}. On the ordinary positive representation these are just identities. A forward chain has no incoming calls except from its designated earlier source or its preceding forwarding state. With earlier sources frozen it is eliminated from the far end of the chain by splitting the level and substituting the value, since no other state then depends on that forwarding coordinate. One can equivalently do the calculation with arbitrary positive calls first, replacing them by these chains to implement the corresponding block. Complementing the odd coordinates classically turns each such alternating positive block into signed least syntax. Finite conjunction, disjunction and numerical choices of same-sign states are the elementary rows of Section~\ref{p:blocks}, with opposite-sign reads represented by implication to falsity.

To check the semantics, split off $b$ at its minimum level using Lemma~\ref{p:split}. With $b$ fixed, use Lemma~\ref{p:tri} to solve the remaining components in dependency order. Acyclic gates can be eliminated after their inputs are solved. The inductive level assignment gives each new highest binder minimum level within its own component, which is exactly the condition needed for the next splitting. Induction on the number of binders now identifies the original effective operator and all of its extremality tests, as in Lemma~\ref{p:compile}. Thus the bound holds without expanding a deeper syntax in the target.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{p:occ}]
$\mathsf L_d$ is contained in $\mathsf J_{d-1}$, since below the last marked binder on a chain there is at least one further binder of the same component. Indeed the path from that binder to the witnessing occurrence and its return stays in that component. For the lower bound on $\mathsf O_d$, a bound on path length alone would not count sibling binders. Use the \emph{particular} construction of Lemma~\ref{p:lin}, where each next-level expression is inserted only once, so each resulting recursive component has at most $d$ binders in total. Both translations used after that lemma preserve this stronger property. Finally $\mathsf O_d$ is contained in $\mathsf J_d$ by counting witnesses at distinct binders. Apply Lemma~\ref{p:peel} for the upper bounds and Theorem~\ref{p:cal} and Corollary~\ref{p:equalTI} for the comparisons. The consistency assertion follows by taking the upper-level witnessing proof given by the occurrence-restricted translation and applying second incompleteness at the lower level.
\end{proof}

\subsection{An exact count for predicate supports}\label{p:treeports}

There is an exact answer for the total number of non-strict references if we ask which sets a formula can define by the existence of a number realizer. The difficulty with simply applying Lemma~\ref{p:negative} is that the last self-reference, originally strict, becomes non-strict. We treat that last row by a tree of finite attempts to witness nonmembership.

\begin{thm}[One level per non-strict reference]\label{p:exactO}
For every $s\ge0$ the following classes of sets of numbers are equal.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item the standard extensions of $\Bc{s+1}$ formulas,
 \item the supports of $\mathsf O_s$ formulas,
 \item the supports of formulas in $\mathsf O_s\cap\mathsf L_{s+1}$.
\end{enumerate}
The transformations are effective. In \textup{(iii)} the formula can be chosen so that its ordinary Boolean extension is the same set. The support classes are strictly increasing. In particular for every $s$ some $\mathsf O_{s+1}\cap\mathsf L_{s+2}$ predicate has no $\Pm$-provably equivalent $\mathsf O_s$ predicate.
\end{thm}

\begin{proof}
For \textup{(ii)} to \textup{(i)}, form the realizing formula of Section~\ref{p:real} directly, without factoring. Each recursive reference is read exactly once on an enlarged argument. The computation graph in $\Run$ occurs only as a coefficient and the test for the output occurs positively and strictly. No new implication domain lies on a live path except for the domain corresponding to an original implication domain. Thus the same count $s$ suffices for the realizing formula. Existentially quantify its program argument and apply the classical interpretation of Lemma~\ref{p:peel}. The inclusion of \textup{(iii)} in \textup{(ii)} is immediate.

For the converse, begin with a classical block, normalizing its ports by Lemma~\ref{p:lin}. Independent coefficients have already been translated, working in syntax order. Use the negative clauses of Lemma~\ref{p:read} at ordinary logical operations and at all rows except the last. We give the replacement for the last row uniformly for an arbitrary realizing relation $\rho$ on its preceding input, writing $X=\Supp\rho$. If there is no preceding input omit its port. In the classical evaluation the last row now has the form
\begin{equation}\label{p:treeF}
\begin{split}
 F_X(Y)(u)=\exists a\,\forall t\,\exists b\,\bigl(& E(u,a,t,b)\\
 {}&\land \forall v\,(G(u,a,t,b,v)\to \neg X(v))\\
 {}&\land \forall v\,(H(u,a,t,b,v)\to Y(v))\bigr).
\end{split}
\end{equation}
All coefficients are independent of $X,Y$. For the state $z$ we have $z\notin\mu F_X$ precisely when there is a set $Z$ containing $z$ such that, for every $u\in Z$,
\begin{equation}\label{p:treeBad}
   \forall a\,\exists t\,\forall b\,
   \bigl(\neg E(u,a,t,b)\ \lor\
      \exists v\,(G(u,a,t,b,v)\land X(v))\ \lor\
      \exists v\,(H(u,a,t,b,v)\land Z(v))\bigr).
\end{equation}
Indeed the complement of any such $Z$ is pre-fixed, and for the converse use the complement of the least solution.

\topic{A tree with positive queries only}
Seek a binary characteristic function for $Z$, a value $t$ for each pair $(u,a)$, and for every triple $(u,a,b)$ a choice among the three alternatives and its witness $v$ when applicable. Interleave all their entries in a single sequence of numbers by fixed primitive recursive addressing. Entries with no obligation may be arbitrary. In the ordinary standard model, a solution of \eqref{p:treeBad} supplies a sequence by choosing least witnesses and least coded successful alternatives.

At a finite sequence $p$ check the binary digits already supplied and require $Z(z)=1$ as soon as its digit is present. For each of the first $|p|$ triples in a fixed enumeration, if $Z(u)=1$ and the required entries are present, check the selected alternative. A wrong tag fails, and a missing entry postpones the test. For a third alternative also wait for $Z(v)$. The second alternative requests $X(v)$ positively. All supplied entries are permanent. Each obligation of an infinite sequence is eventually tested. A node extends a previous one by appending one entry and passing all tests. Start at the empty string, denoted by $o$. The resulting successor relation has the form
\begin{equation}\label{p:treeR}
 R_X(p,p')=T(p,p')\land
       \forall r\,\bigl(D(p',r)\to X(g(p',r))\bigr).
\end{equation}
Here $D$ selects the finitely many complete second-alternative requests, by their tags and the available sequence entries, with $r<|p'|$. Both $D$ and $g$ are primitive recursive. $T$ checks extension, tags, digits and all coefficient tests, with no live letter. The query list and $T$ depend on $z$, suppressed in the notation. Thus in the standard model
\[
                        z\in\mu F_X
            \quad\Longleftrightarrow\quad o\in\Acc_{R_X}.
\]
In this external argument a nonaccessible node has a nonaccessible successor, from which we can take the least one in the coding. No corresponding intuitionistic inference is being made.

\topic{The support of this tree}
Use a translation of $T$ by the negative logical clauses, reading completed coefficients by their already translated supports. This has the required support and Boolean extension. In the finite query part of \eqref{p:treeR} use the open letter \emph{once}, as written, with realizing relation $\rho$. For any fixed $p,p'$ this part has evidence exactly when all the requested numbers belong to $X$. In the forward direction apply the evidence to each requested index and its true decidable test. In the other direction a finite table of the finitely many required realizers is enough to return the appropriate code on each request. No uniform selection of realizers for all of $X$ is needed.

Now use $\Acc_{R_X}(o)$, with the translated edge, in place of the last row's least predicate. The constant recursive index in the proof of Proposition~\ref{p:small} works for any edge whose support is the intended relation. Induction on accessibility gives evidence on every accessible node. The set of all pairs whose first coordinate is accessible is pre-fixed for the realizing operator, giving the converse. Double negation \emph{outside} the resulting accessibility predicate provides uniform evidence on true instances. Its self-reference remains strict. The preceding letter occurs once, negatively, inside the edge. For every choice of $\rho$ the required support identity now holds at this last row.

\topic{Completion}
For the earlier rows apply the support calculation of Lemma~\ref{p:read}, using the identity just proved for every trial relation at the boundary. All other quantifications and choices use the usual negative clauses. At each new block repeat the construction on its own independent coefficients. Boolean truth is preserved by the same calculation with ordinary sets. A block of length $m$ uses one binder per row, one reference per binder, and only the $m-1$ references to preceding rows can be non-strict. No closed coefficient joins the active component. This proves \textup{(iii)}.

Finally diagonalize over the $\Bc{s+1}$ formulas using truth at level $s+2$ as in Theorem~\ref{p:diagH}. The support calculation just proved gives a witness in the asserted small syntax. Any provable equivalence in $\Pm$ would preserve support at each numeral by realizability, which proves strictness.
\end{proof}

The tree construction separates two possible readings of a reduction. It preserves supports in the standard model at every open trial. An interpretation of the induction schemes would have to prove the required comparisons with arbitrary definable trials \emph{in the target theory}. The equivalence with a tree of counterexamples used in \eqref{p:treeBad} is external. Thus Theorem~\ref{p:exactO} does not remove the one-level gap for the $\Pi^0_2$ or ordinal bounds in Theorem~\ref{p:occ}.

\subsection{A two-level interpretation with one non-strict reference}\label{p:tworow}

At the first step one can also improve the proof-theoretic lower estimate without appealing to support.

\begin{prop}\label{p:Bi2}
There is an interpretation fixing arithmetic of $\Bi2$ in the $\mu$-only theory with at most two binders and one non-strict reference in each recursive component. With three binders per component one can require in addition that each binder have only one occurrence of its own letter. In either version all one-level blocks can be translated strictly.
\end{prop}
\begin{proof}
For a pair of rows of \eqref{p:row} write $X$ for the current letter and $Y$ for the other. Fuse all the test tuples by tagging. Each row then has the form
\[
 K_i(X,Y)(x)=\exists a\,\bigl(E_i(x,a)\land
       \forall b\,(R_i(x,a,b)\to (L^-(b)\to L^+(b)))\bigr).
\]
Here $b$ carries the old indices, test and endpoints. The guard checks the tag and old guard. At a live negative endpoint $L^-$ reads $Y$, and otherwise reads the coefficient oracle. At a live positive endpoint $L^+$ reads $X$, and otherwise the oracle. Each selector uses a single occurrence of its letter in a disjunction guarded by the two decidable alternatives. Thus these are intuitionistic equivalences. The numerical endpoint restriction is automatic for two levels. In one level the negative endpoint is always a coefficient.

Set $G_i(Y)=\mu X.K_i(X,Y)$, antitone in $Y$. Direct expansion
\[
                  S=\mu X.K_0(X,G_1(X))
\]
uses two binders, with only the occurrence inside $G_1$ non-strict. To use each letter once, take instead
\[
                  S'=\mu X.G_0(G_1(X)).
\]
There are three binders. The two inner ones use their own variables strictly, and the outer variable occurs exactly once through two implication domains.

To justify the substitution, put $T=G_1(S)$. The proof of Lemma~\ref{p:crossed} with the two different rows gives $S=G_0(T)$. Explicitly $B=G_0(T)\inc S$ and $T\inc G_1(B)$, whence $K_0(B,G_1(B))\inc B$ and $S\inc B$. Conversely, if $G_0(G_1(A))\inc A$, put $C=G_0(G_1(A))$. Then $G_1(A)\inc G_1(C)$ and $K_0(C,G_1(C))\inc C$, so every such trial contains $S$. To carry out the argument using only the three-binder linear syntax, start at $S'$, since its equation gives closure and indeed equality for $K_0(-,G_1(-))$ there. Every pre-fixed $A$ for the latter satisfies $G_0(G_1(A))\inc A$ by ordinary leastness of $G_0$ with its argument fixed. This proves the required leastness directly in the restricted language. Coefficient substitution is legitimate by decidable tagging and extensionality, as in Proposition~\ref{p:expand}.
\end{proof}

In particular the proofs using the truth operator of Section~\ref{p:cross} can be carried out with one occurrence per binder and only one non-strict return by using three binders. This also follows directly by fusing the positive demands of that table into one universally indexed endpoint, with a choice of disjunct made by the numerical action. The implication state supplies the sole live antecedent. The extra binder here is the price of this construction. Its necessity is left open.

\subsection{How large must a replacement predicate be?}\label{p:replacement}

There are two distinct size questions. A proof of an arithmetical sentence can become long in a smaller theory, as in Theorem~\ref{p:bb}. But even if proofs of equivalence are free, the shortest \emph{formula} defining a predicate can itself exhibit the same growth. We use parameter-free unary formulas and count all symbols, including the definitions of any abbreviations. Throughout we ask for provable equivalence in the full intuitionistic theory $\Pm$.

\begin{dfn}
For a source class $\mathcal A$ and a replacement class $\mathcal B$ put
\[
  \lambda_{\mathcal B}(E)=
   \min\{\,|B|:B\in\mathcal B,\
                 \Pm\vdash\forall x\,(E(x)\leftrightarrow B(x))\,\}.
\]
It is undefined if the set is empty. Write $h_{\mathcal A,\mathcal B}(n)$ for the maximum of the defined values over $E\in\mathcal A$ of length at most $n$, with empty maximum zero. Let $\mathcal A_*$ consist of $\mu$-only formulas with at most two binders in total and at most one non-strict bound-letter occurrence.
\end{dfn}

\begin{thm}[Eliminability and formula size]\label{p:formBB}
For either of the pairs
\[
 \bigl(\mathcal A_*,\Sm\bigr), \qquad
 \bigl(\mathsf L_{d+1},\Rm d\bigr)\quad(d\ge1)
\]
the following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item The set of eliminable source formulas is $\Sigma^0_1$-complete under many-one reductions.
 \item For constants $a,b$ depending only on the pair and the coding,
 \[
     \mathrm{BB}(n)\le h_{\mathcal A,\mathcal B}(an+a),
       \qquad
     h_{\mathcal A,\mathcal B}(n)\le \mathrm{BB}(bn+b).
 \]
 \item The same lower bounds hold if replacements are allowed to have merely the same support in the standard realizability interpretation. On the positive instances of the reduction there are replacements already in $\Smu$ for the first pair and in $\mathsf L_d$ for the second.
\end{enumerate}
\end{thm}

\begin{proof}
Use finite strings for formulas, with a unique numerical code for each string. We first construct for each pair a fixed formula $D(x)$ of the source class with two properties. For every valid code $e$ of a replacement formula $B_e$ we have
\begin{align}
  \Vert D(\bar e)\Vert\ne\varnothing
       &\ \Longleftrightarrow\ \Vert B_e(\bar e)\Vert=\varnothing,
         \label{p:dflip}\\
   \Pm&\vdash D(\bar e)\leftrightarrow C_e
         \quad\text{for some closed formula $C_e$ in the smaller syntax.}
         \label{p:dsmall}
\end{align}
There is no assertion of a single replacement valid uniformly in $e$.

For the first pair these are exactly the two properties of the diagonal in Proposition~\ref{p:small}. The substituted state code uses just arithmetic. The only two binders are those of the truth predicate in \eqref{p:crossdef}. Its one non-strict occurrence is unchanged. For the second pair use Proposition~\ref{p:support} to compute a classical $\Bc d$ formula $F_e$ defining the support of $B_e$. In $\Bc{d+1}$ evaluate the code for $\neg F_e$ at $e$ using the truth definition of Theorem~\ref{p:reflB}. The map sending $e$ to the formula code can be implemented by primitive recursion on finite trees at fixed $d$, defaulting to a fixed code at invalid inputs. Use Lemma~\ref{p:lin} and the translation of Lemma~\ref{p:negative} with $Q=\bot$ on this one formula. It is in $\mathsf L_{d+1}$, and Lemma~\ref{p:read} gives \eqref{p:dflip}. At each standard numeral, computation of the syntax map and disquotation give a classical proof of equivalence to $\neg F_e(\bar e)$. Translate this proof too. In normalizing the smaller formula use its actual block sizes, without padding with an extra row. Its translated version belongs to $\mathsf L_d$, giving \eqref{p:dsmall}. If the code map is written using a graph formula, insert its unique output by existential quantification outside the truth definition. This adds no fixed point.

Now let $w$ be a blank-input program. Let $G_w(x)$ assert that $x$ is a valid replacement code and that $w$ has not halted within $|B_x|$ steps. Use the fixed primitive recursive test for this assertion, with a binary numeral for $w$. Set
\[
                           E_w(x)=G_w(x)\land D(x).
\]
Its length is at most $a|w|+a$. If $w$ never halts, \eqref{p:dflip} rules out every replacement at its own code, even by equality of supports. If $w$ halts at time $t$, the guard is false at all codes of length at least $t$. This is provable in $\HA$ from the finite run and persistence of halting. There are finitely many remaining strings. Arithmetic proves their exhaustive enumeration by the bound on their lengths, and verifies the guard individually. Hence $E_w$ has the replacement
\[
                 \bigvee_{\substack{e\ \text{valid}\\ |B_e|<t}}
                       (x=\bar e\land C_e)
\]
using \eqref{p:dsmall}, with the empty disjunction interpreted as falsity. Yet every candidate of length strictly less than $t$ is ruled out at its own code by \eqref{p:dflip}. The guard on these codes is true and realizable. Thus even a support-preserving replacement must have length at least $t$.

This is a many-one reduction of the halting problem, and the original proof-based test is recursively enumerable by searching through formulas and proofs. Choosing a maximally long halting computation at length $n$ gives the lower estimate. A fixed search program with its source formula written as data can stop at the first replacement proof it finds, waiting at least the length of the replacement before halting. It has length at most $bn+b$ and bounds the minimum on every eliminable input of length at most $n$. This proves the upper estimate for provable equivalence.
\end{proof}

In particular no total computable operation, even one allowed arbitrary behaviour on noneliminable inputs, can be guaranteed to output a correct replacement on every eliminable input. Otherwise maximizing its output length over the finitely many inputs of length at most $n$ would give a recursive upper bound. Partial search on the eliminable domain remains possible. The assertion about supports in part \textup{(iii)} is a lower bound only.

\section{Cyclic proofs with unbounded strict components}\label{p:circles}

We now extend the comparison of signed levels to circular derivations. The extension allows arbitrary alternation in a strict component of a \emph{circular} proof, even when the proof itself contains non-strict definitions elsewhere. A direct classical interpretation of the end formula does not suffice for this purpose. In classical logic the two negations used to simulate a greatest point can make strict and non-strict syntax behave very differently from the intended intuitionistic restrictions.

Use first-order single-succedent intuitionistic logic over arithmetic with full induction axiom leaves. Use ordinary cut, structural and logical rules, equality replacement and number substitution. At either kind of fixed point use one-step unfolding on either side. A regular proof is a finite presentation whose every infinite branch has a successful occurrence thread starting on some suffix. It follows side occurrences or immediate constituents, chooses one copy at contraction, changes side in an implication domain and cannot start \emph{as a continuation} in a new cut formula. It is successful if there are infinitely many unfoldings and the outermost recurrent binder is a left $\mu$ or a right $\nu$. Bound calls point back to their binding position. With positive bodies the dominant side recurs consistently. Use $\operatorname{Cyc}(T)$ to impose the formula restrictions of $T$ at every vertex.

\begin{thm}[Mixed restrictions in circular arithmetic]\label{p:circle}
For each $d\geq1$,
\begin{align*}
 \operatorname{Cyc}(\Hi d)&\twosame\operatorname{Cyc}(\Hm d)
           \twosame\operatorname{Cyc}(\Rm d)\twosame\Bc d,\\
 \ord(\operatorname{Cyc}(\Hi d))&=\ord(\operatorname{Cyc}(\Hm d))
          =\ord(\operatorname{Cyc}(\Rm d))=\ord(\Bc d).
\end{align*}
In particular $\operatorname{Cyc}(\Sm)$ agrees with $\Ta$ on $\Pi^0_2$ sentences. Its ordinal is at most $\ord(\Bc1)$, strictly below that of $\operatorname{Cyc}(\Hi2)$. The corresponding adjacent consistency separations and the bounds of Theorem~\ref{p:bb} hold with the indicated cyclic proof measures.
\end{thm}

We state exactly which earlier results the proof uses. In the companion paper \cite[Sections 10--11]{Mix} the internal comparison, its two-copy implementation, and the proof by occurrence annotations establish the following facts.
\begin{enumerate}
\item For a positive ordered system, freeze the earlier predicate values and solve the later tail to form an effective operator $H$ at a least level. There is a first-order definable transitive relation $\prec$ on $I=\mu H$ with induction for all tests and
\[
        x\in I\ \Longrightarrow\ x\in H(\{z\in I:z\prec x\}).
\]
For an alternating positive block of length $m$ beginning at this level, the comparison needs only blocks of length at most $m$. The construction uses the least binary solution $L$ of $L(x,y)=H(\{u:K(u,y)\})(x)$ where $K(u,y)=\neg H(\{z:\neg L(u,z)\})(y)$. The strict order is $K$ restricted to $I$. The dual inner tail shares the first $m-1$ levels with the unshifted outer computation. This is a statement in a classical target.
\item At a least level one can use the whole $I$ as a distinguished bound and the predecessor sets as smaller readings. Each member $x$ of the current reading can be unfolded in $H$ at the smaller reading determined by $x$. Preserve all earlier bounds and restore all later ones to their distinguished values. At a greatest level use the exact solution for the earlier bounds and simply restore the later bounds. With dependent orders tag a bound by the tuple of earlier choices, order comparable tags only within the same fibre, and take a single distinguished point above all tags. Invalid tags read as empty. These comparisons have induction by the fibre proof and the one extra case.
\item In a finite annotated graph, hypotheses at all premises subject to the inherited weak and strict comparisons imply the conclusion locally. If every infinite branch carries a slot surviving eventually with infinitely many strict steps, the local implications give the assertions at all vertices by simultaneous size-change induction \cite[Theorem 1]{GO}. The hypotheses and assertions may contain any other universally closed first-order parameters.
\end{enumerate}
The classical language of alternating positive blocks of length at most $d$ used here is available in $\Bc d$. One expands a tagged family one binder per level and uses Lemma~\ref{p:compile}(ii). Conversely a first-order classical rank-$d$ target can be used throughout and compiled at the end. The principal extra claim needed here is that the comparisons in (i) remain inexpensive inside a strict component even if its length exceeds $d$.

\subsection{Heads and two signed readings}

For circular proofs we must be able to delay every observation. An evidence code $e$ has a partial recursive head $\operatorname{hd}(e)$ returning a tagged record $h$. Validity $V_A(e)$ is
\[
            \exists h\,(\operatorname{hd}(e)=h\land W_A(h)).
\]
An arithmetic atom or external letter requires unit and its actual truth. A pair requires two valid child codes, an injection the indicated valid child, and an existential a witness and a valid code. For a universal require a function record $g$ and, for each number $a$, a returned code $b$ with $V_{B(a)}(b)$. For an implication the function requirement is
\[
        \forall a\left(V_B(a)\to
           \exists b\,(\Ev(g,a,b)\land V_C(b))\right).
\]
At a fixed point the predicate on pairs $(x,h)$ is the extremal solution of the body requiring a fold record containing a valid child for the unfolding. An open recursive call on a code first reads its head and uses the assigned predicate on that head. In particular every approximate reading also depends on the code only through its partial head. The negative of a validity statement allows failure to produce any head at all.

Use the positive signed reading for a left occurrence and the negative signed reading for a right occurrence. In a classical target push the signs through the head tests, using conjunction and disjunction in their respective polarities and reversing at the antecedent of implication. At a negative binder take the dual. This gives a positive system within each component since returning calls have even polarity change. Term environments and heads are additional state coordinates. No new recursive dependency or sign change of an original call is introduced. Interpret one sign at a time, solving imported components first. At the exact solution the readings are complementary by classical duality. Closure, extremality and substitution hold for arbitrary definable tests, so two closed presentations of an instantiated formula agree at corresponding assignments. At the approximating bounds of (ii), signed readings imply their exact versions and the signed logical operations retain their local clauses.

\begin{lem}[Cost of the signed readings]\label{p:cheap}
All exact readings and the comparisons in (i)--(ii) are available at classical rank $d$ for any fixed finite list of formulas of $\Rm d$.
\end{lem}
\begin{proof}
For a non-strict component push signs as above and group the binder states by runs of equal kinds. By Lemma~\ref{p:compile} or the signed-template calculation of \cite{Mix} this gives at most $d$ alternating levels, with the next binder at the same or immediately following level. The effective comparisons of (i) thus use at most $d$ levels.

For a strict component first use the unsigned positive interpretation. No implication domain within the component is active. The proof of Lemma~\ref{p:factor} applies to the head version as well. A required head contributes the positive condition that it exists and has the prescribed shape, and each child demand is guarded by its recorded value. A function challenge has a guard independent of the live letters. Determinism permits the existentially returned head or result code to be read as a convergence test plus universal conditions on each possible return. The fold clause is just one such projection. All active predicates therefore occur as independent universal demands. After solving later binders by Lemma~\ref{p:box}, each effective operator at a level, with earlier values fixed, has the form
\[
                    H(Z)=C\land[R]Z
\]
with $C,R$ independent of $Z$. This also works for a finite row family by tagging the states and taking the union of demands to the tagged target. Eliminating a later level propagates those demands by finite reachability as in Lemma~\ref{p:factor}. The coefficients are obtained by arithmetic operations and successive single-level accessibility definitions over completed predicates.

Within a strict component every returning call is reached without an implication domain. The opposite signing therefore complements the whole component and interchanges all kinds. Its effective operator is the dual of the displayed one with the earlier complementary parameters. That dual is $\neg C\lor\exists y\,(R(x,y)\land Z(y))$. Both forms are single-level positive operators over completed coefficients. In particular (i) for any required least comparison uses rank one, independently of the original alternation count. This argument also computes the exact solutions and all later solutions with earlier bounds fixed. At each new component, every imported validity relation is a completed parameter. Thus (ii) only makes finite use of the same operations.
\end{proof}

\subsection{Local implications with evidence}

\begin{proof}[Proof of Theorem~\ref{p:circle}]
A proof vertex with assignment $\eta$ and input codes $\vec e$ has a closure code $p_v(\eta,\vec e)$. This constructor just stores the finite graph index and the indicated parameters. Demanding its head runs a partial recursive interpreter. We specify its actions in the rule argument below. All branches in the interpreter are effective on the data. The classical case splits on predicates are performed \emph{in the proof of correctness}, not by this interpreter.

Use a finite annotation of each occurrence by a position in its originating syntax tree, advancing to the chosen constituent or unfolded body. A returned letter restores the binder parameters with the new argument. At a cut start a new annotation for the introduced occurrence. Positions and signs are finite. The numerical assignments are universally quantified in the local assertion. As in the occurrence construction of \cite[Section 8]{Mix}, impose agreement of the closed pattern at that position with the current formula by equating their corresponding terms for all values of the matching bound variables. This finite condition is preserved by instantiating the comparison at a chosen witness or substituting the recorded binder at a call. At contraction duplicate both the code and the annotation. Crossing into an independent component starts its distinguished tuple. Within a component inherit the bound tuple unchanged on a logical step. Use (ii) at a binder, including for a thread that changes sides between unfoldings.

The assertion at an annotated vertex denies that all left codes have their positive lower readings and the closure for the succedent has its negative lower reading, under the agreement conditions. We show the local implication from its premises. Suppose the denied configuration holds.
\begin{enumerate}
\item Identity forwards its input, contradicting the complementary exact readings. Falsity on the left has no valid code. Structural and numerical rules forward the premise with the changed list of codes or numerical assignment. Agreement gives the required transfer of the input and output readings.
\item A right product, injection or witness returns the prescribed record with premise closures as children. Failure selects a failing child with its inherited bound. A right arrow or universal returns a function index constructing the body closure on any input. The negative signed clause supplies an input with the positive reading if an antecedent is required, and a negative reading of the body at that input. There is no divergence or wrong-tag alternative for these constructors. At a right fold the returned head is a fold, so the negative signed reading of the fixed point on that head unfolds by (ii) to the failed child at the stepped bounds.
\item At a left product, sum, existential or fold, the interpreter forces the given input. The matching head exists. Its children have the indicated positive readings, at the stepped bounds for the fold. Use the selected premise and forward its head. For a left universal obtain the returned code at the term value, supply it as the new input and forward the premise.
\item For left implication let $g$ be the function head of the input, and $u$ the first premise closure. The positively signed function clause at the current bounds implies, for this $u$, the disjunction of the negative signed antecedent at $u$ and the existence of a result code $b$ of $g(u)$ with the positive signed consequent. This follows by pushing signs before taking the lower readings. In the first case take the first premise. In the second the interpreter obtains this same $b$ by determinism, gives it to the second premise and forwards the head of that premise. Its negative output reading persists because the partial heads agree. No test of whether $u$ has an exact realizer is required in this second case.
\item At cut let $u$ again be the first premise closure. By exact complementary validity either $u$ has the negative reading, giving the first premise, or it has the positive reading. In the latter case the interpreter passes $u$ as an unforced code to the continuation and forwards that result. The new occurrences use distinguished bounds. The other annotations continue unchanged.
\end{enumerate}
The fixed arithmetic axiom leaves have valid codes by direct computation. At a number induction leaf, given base code $u$ and step code $g$, return a function whose value code at zero is $u$ and whose value code at $k+1$ is a delayed application of $g$ to $k$ and the previous code. A delayed application is a code which on demand reads the function record, runs its index on the argument and forwards the resulting head. Number induction on the exact validity formula proves its validity at every $k$. Since the negative lower reading implies exact failure, this closes the leaf. The same description covers universal closures and paired input presentations of the axiom.

In each nonterminal case there is a premise with the denied configuration. These choices satisfy the slot comparisons in (ii). The argument still works at a divergent forwarded computation since the new occurrence has the very same partial head. This is the reason for using heads as the arguments of the inductive predicates. An arbitrary approximate predicate on code numbers need not be invariant under a change of program index.

An infinite branch has a successful thread by the source hypothesis. In the annotated graph it eventually stays in a single component. The sign at a left occurrence is positive and at a right occurrence negative, so a dominant left $\mu$ or right $\nu$ becomes a least level after signing. The corresponding slot survives all less significant unfoldings and decreases at each return. Crossing an implication domain changes the sign but preserves this slot. The simultaneous induction (iii), with Lemma~\ref{p:cheap}, now proves all local assertions in the classical rank-$d$ target. At distinguished bounds the root closure is valid on every valid environment.

At a numerical universal-existential conclusion read the witness record and its arithmetic test. For a certificate of transfinite induction use exactly the progress argument of Lemma~\ref{p:prog} with unit heads at $U$. More explicitly, from actual progress and a valid predecessor function, feed each actual edge witness as valid evidence, obtaining $U$ at the predecessor. Thus the unit at the current argument is valid. A constant function producing these unit codes realizes progress under the progress assumption. Applying the root code for transfinite induction yields $\forall x\,U(x)$. The order axioms are read by supplying the incoming edge witnesses and observing the output records. This proves both upper bounds with a free predicate.

For the converse every finite Park proof can be expanded into a circular proof in the same syntax restrictions. Use an unfolding, cut on the body at the proposed invariant, and lift the recursive comparison through the connectives, reversing direction under implication domains. At an inner binder unfold both specialized copies and return to that comparison on its own variable. Infinitely many outer returns give the original left least or right greatest thread. Otherwise follow the corresponding side in the outermost recurrent inner comparison. Positivity restores the side at its returns. All substitutions of closed predicate formulas leave the rank restriction and strict components intact. This is the converse construction in \cite[Section 8]{Mix}, and uses only single-succedent rules here. Theorem~\ref{p:cal} and Corollary~\ref{p:equalTI} give the asserted equalities.

The strict numerical statement follows from $\Sm\subseteq\operatorname{Cyc}(\Sm)\subseteq\operatorname{Cyc}(\Rm1)$ and the endpoints already proved. The adjacent separating sentence is $\Con(\Bc d)$, available by the finite proof at $d+1$ and excluded by the upper bound at $d$ under consistency of $\Bc d$. Circular proof checking is decidable because occurrence paths and their recurrent priorities are a finite parity automaton with an option to wait for a suffix, and universality on branches of a finite graph is decidable by determinization and a finite cycle test. Therefore the proof-length argument applies to the pairs $(\operatorname{Cyc}(\Hi{d+1}),\operatorname{Cyc}(\Rm d))$, using literal finite encodings of the graphs.
\end{proof}

\section{Examples and further questions}\label{p:limits}

\topic{Relationship with alternation}
Strictness of classical fixed point alternation as an expressive hierarchy in arithmetic has a substantial history, including Bradfield's argument \cite{Brad}. The classical diagonal in Theorem~\ref{p:diagH}(i) belongs to that tradition. Our use of a coded signed block is to verify the induction axioms \emph{internally}, obtaining a separation of arithmetical theorems, and to compare the support of number realizers with classical extensions even when strict components are exempt. No identification of different conventions for alternation depth is needed.

\topic{How sharp is the small definition?}
The predicate in Section~\ref{p:cross} uses the smallest possible positive number of non-strict occurrences. There is also a lower bound on interaction. If every recursion is completed before it occurs in another definition, the rank is at most one. By Theorem~\ref{p:cal} and Lemma~\ref{p:t1}, allowing arbitrary positive bodies of this kind gives the same $\Pi^0_2$ consequences as $\D$. Hence such definitions cannot give this separation, even if their number is unbounded across proofs. At rank two the single crossed example suffices. At higher levels Theorem~\ref{p:occ} gives the optimal crossing count. For the total number of non-strict references per component there is a gap of at most one level for arithmetic and ordinals. For the sets defined by existence of a number realizer, Theorem~\ref{p:exactO} gives an exact hierarchy with one new level per such occurrence.

\topic{Finite calculations}
The accompanying scripts provide small checks with no role in the metamathematical proofs. On two states and seven finite Heyting algebras, \texttt{normal\_form.py} tests \eqref{p:boxeq} for 375,970 choices of $R,L$. Dropping $\Acc_R$ changes the least point in 263,437 cases. The script \texttt{crossed\_and\_phase.py} checks 28,224 finite monotone-antitone operators, finding 20,201 instances with unequal crossed solutions. The agreement in Theorem~\ref{p:reflectD} therefore needs a separate syntax induction.

The script \texttt{signed\_blocks.py} compares separate evaluation of two dependent blocks with simultaneous solution of both shifted copies at all coordinates. Its rows have the form
\[
  (a_i\land(X_{i-1}\to(X_i\lor b_i)))\lor
       (P\land(X_{i+1}\to(c_i\lor X_i))),
\]
with missing neighbours replaced by $P$. The second block reads the first coordinate of the first block as $P$. In the shared representation a negative occurrence reads the opposite copy. The script exhausts the $3^7$ pairs of one-level instances over the three-element chain and checks 18,000 seeded cases with maximal level counts from two to five over three algebras. All coordinates agree. These tests concern the indicated rows, not quantification over proof codes.

\topic{Remaining questions}
Theorems~\ref{p:mainA} and \ref{p:mainC} distinguish the original theories already at $\Pi^0_1$. They leave open whether the interleaving in Corollary~\ref{p:interleave} can be tightened for arbitrary intuitionistic end formulas. The forcing argument gives transfinite induction at the same rank but uses a non-strict regularization of the live predicate. Whether the intuitionistic signed block language itself matches the ordinal of its classical counterpart at each rank is a finer question. Another problem is to determine the effect of restricting number induction to the unexpanded arithmetic language. Both truth constructions here use induction with the new predicate.

\end{document}